\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm,top=27mm,bottom=26mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,newtxtext,newtxmath,microtype,booktabs}
\usepackage{xcolor,array}
\definecolor{link}{HTML}{124E6B}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksdepth=3,
  pdfauthor={Chung Pang Mok and Satyabrat Sahoo},
  pdftitle={Beal's conjecture over ℚ(√2)}]{hyperref}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\N}{\mathrm N}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\file}[1]{{\small\texttt{#1}}}

\theoremstyle{definition}
\newtheorem{defn}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[1]
\begin{document}
\title{\large Beal's conjecture over \texorpdfstring{\(\mathbb Q(\sqrt2)\)}{Q(sqrt 2)}}
\author{Chung Pang Mok}
\address[Chung Pang Mok]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China}
\email{cpmok@simis.cn}
\author{Satyabrat Sahoo}
\address[Satyabrat Sahoo]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai 200433, China}
\email{sahoos@simis.cn}
\thanks{Satyabrat Sahoo is the corresponding author.}
\dedicatory{\upshape January 3, 2027}

\begin{abstract}
For all integers \(p,q,r\ge4\), we prove that the generalized Fermat
equation \(x^p+y^q=z^r\) has no nontrivial primitive solutions in
nonunits over \(\mathbb Q(\sqrt2)\). We first show that any such solution would satisfy
\(h(x^p:y^q:z^r)<47.70109\) and \(\max\{p,q,r\}\le137\).
We derive the height bound from the spectral inequality in OpenAI's
Lean proof of Beal's conjecture and a local calculation at the
ramified prime above \(2\). We use the two real embeddings to bound
the relative powers of \(1+\sqrt2\) and complete the proof by a
finite computation.
\end{abstract}
\vspace*{-10pt}
\maketitle
\thispagestyle{plain}
\vspace{-14pt}

\section{Introduction}\label{sec:intro}

Beal's conjecture asserts that if \(x,y,z\) are positive integers
satisfying the generalized Fermat equation
\begin{equation}\label{eq:beal}
                         x^p+y^q=z^r
\end{equation}
for integers \(p,q,r\ge3\), then \(x,y,z\) have a common prime
divisor.
In other words, this conjecture states that equation~\eqref{eq:beal} has no
nontrivial primitive integer solutions for \(p,q,r\ge3\).
The triple \((p,q,r)\) is called the \emph{signature} of
\eqref{eq:beal}. The proof of Beal's conjecture by
OpenAI~\cite{B,Lean} uses a height inequality for sums of powerful
integers.

What happens if we replace \(\mathbb Z\) by \(\mathbb Z[\sqrt2]\)?
When \(p=q=r=n\), Jarvis and Meekin~\cite[Theorem~1.3]{JM} proved
that the Fermat equation
$
                         x^n+y^n=z^n$
has no nontrivial solutions over \(\mathbb Q(\sqrt2)\) for any
integer \(n\ge4\). If we allow the three exponents to vary
independently, there are nontrivial solutions even over
\(\mathbb Z\). For instance,
$
                  (2^7)^5+(2^5)^7=(2^9)^4 .
$
Here all three bases are divisible by \(2\).

\begin{defn}
We call a solution \((x,y,z)\in\mathbb Z[\sqrt2]^3\) of
\eqref{eq:beal} \emph{nontrivial} if \(xyz\ne0\) and
\emph{primitive} if \((x,y,z)=\mathbb Z[\sqrt2]\).
A \emph{primitive solution in nonunits} is a primitive solution
for which \(x,y,z \notin Z[\sqrt2]^\times\).
\end{defn}

\subsection{Main results}\label{sec:mainresults}
We now state the main result of this article.

\begin{theorem}\label{thm:main}
For all integers \(p,q,r\ge4\), the generalized Fermat equation
\[
                         x^p+y^q=z^r
\]
has no nontrivial primitive solutions in nonunits over
\(\mathbb Q(\sqrt2)\).
\end{theorem}

\begin{remark}[Necessity of non-unit and exponent bound 4]\label{rem:exponent-three}
	\leavevmode
	\begin{itemize}
		\item Put \(u=1+\sqrt2\). Then $u \in \mathbb Z[\sqrt2]^\times$ and
		$(u^2)^4+(\sqrt2\,u^2)^5=(u^3)^4.$ Clearly $\sqrt2\,u^2 \notin Z[\sqrt2]^\times$, so $( u^2, \sqrt2u^2, u^3 )$ is a nontrivial primitive solution of signature \((4,5,4)\). Thus the nonunit condition
		in Theorem~\ref{thm:main} is necessary.
		\item The lower bound \(4\) in Theorem~\ref{thm:main} cannot be replaced
		by \(3\). Dividing the bases of Jarvis and Meekin's example
		in~\cite[Eq.~(1)]{JM} by \(\sqrt2\) and rearranging gives
		\[
		(21\sqrt2)^3+(17-9\sqrt2)^3=(17+9\sqrt2)^3.
		\]
		The three bases \(x,y,z\) have norms \(-882,127,127\), so they are
		nonzero nonunits. Since \(yz-3\sqrt2\,x=1\), they generate the unit
		ideal. This is a nontrivial primitive solution in nonunits of
		signature \((3,3,3)\).
	\end{itemize}
\end{remark}
\begin{remark}
For a fixed signature, the units give rise to infinitely many
solutions as soon as there is one nontrivial solution. Indeed,
put \(l=\operatorname{lcm}(p,q,r)\). If \((x,y,z)\)
is a solution of \eqref{eq:beal}, then so is
\[
           \big(u^{kl/p}x,\ u^{kl/q}y,\ u^{kl/r}z\big)
                         \qquad(k\in\mathbb Z).
\]
The three principal ideals remain unchanged. For a fixed signature
with \(1/p+1/q+1/r<1\), the finiteness theorem of Darmon and
Granville~\cite[Theorem~2 and \S1.1]{DG} takes account of this
equivalence. 
\end{remark}
\subsection{Proof strategy}
Suppose that \eqref{eq:beal} has a nontrivial primitive solution in
nonunits with \(p,q,r\ge4\). Put \(H=h(x^p:y^q:z^r)\), where \(h\)
is the absolute logarithmic projective height. Let \(\N\) denote
the norm from \(\mathbb Q(\sqrt2)\) to \(\mathbb Q\).

\begin{itemize}
  \item We first use the nonunit condition to relate the exponents
  to \(H\). Since \(x\) is a nonzero nonunit, we have
  \[
               \frac p2\log 2\le\frac p2\log|\N(x)|\le H .
  \]
  We get the same inequalities for \(q\) and \(r\) by using \(y\)
  and \(z\). Thus an upper bound for \(H\) bounds all three
  exponents.

  \item To bound \(H\), we write the equation as \(A=B+C\), where
  \(A,B,C\) are the three powers up to sign and permutation. At each
  real place, at least two terms have absolute value at least half
  the maximum. We can therefore choose \(A\) with this property
  at both real places, so that
  \[
                    \frac12\log|\N(A)|\ge H-\log 2 .
  \]
  In Section~\ref{sec:height} we apply the spectral inequality to
  the twelve points above \(-B/C\) in the construction
  of~\cite[\S3]{B} and average the resulting inequalities.

  \item We next compute the local contributions. By primitivity
  and reduction modulo \(\sqrt2\), precisely one of \(x,y,z\) is
  divisible by \(\sqrt2\). At the prime above \(2\), the estimate
  depends on whether \(A\) is the power of that base. Combining
  the local estimates in Section~\ref{sec:local} with the spectral
  inequality gives
  \[
                    H<47.70109,\qquad p,q,r\le137 .
  \]

  \item In Section~\ref{sec:first} we replace exponents by divisors
  at least \(4\) and use factorizations and height bounds to rule
  out several pairs of powers. This leaves \(45\) reduced
  signatures up to permutation.

  \item For these signatures we apply the height inequality to
  each term in turn and bound the norms
  of the bases. This gives a finite list of possibilities up to
  units. After factoring out a common unit, a signed sum of two
  powers has the form \(X\pm u^kY\), with \(u=1+\sqrt2\) and
  \(X,Y\) chosen from the representatives of the powers. The two
  real embeddings give upper and lower bounds for \(k\), leaving
  a finite calculation in Section~\ref{sec:mixed}.
\end{itemize}

\subsection*{Structure of the article}
Section~\ref{sec:height} introduces the height notation and the
spectral comparison. Section~\ref{sec:local} computes the local
contributions and derives the height and exponent bounds.
Section~\ref{sec:first} gives the initial exclusions and lists the
remaining signatures. Section~\ref{sec:mixed} eliminates these
signatures and completes the proof of Theorem~\ref{thm:main}.
Section~\ref{sec:verification} describes how to reproduce the
finite calculations.

\section{Heights and the spectral inequality}\label{sec:height}

\subsection{The two real places}
Throughout the proof we put \(K=\Q(\sqrt2)\), \(R=\OO_K=\Z[\sqrt2]\),
\(\pi=\sqrt2\) and \(u=1+\sqrt2\). We write \(\N=\N_{K/\Q}\).
Suppose that \eqref{eq:beal} has a nontrivial primitive solution
in nonunits with \(p,q,r\ge4\). A prime ideal dividing
two bases divides the third. Thus the three bases are pairwise
coprime. We call an element of \(R\) even if it belongs to \((\pi)\),
and odd otherwise. Since \(R/(\pi)=\F_2\), precisely one of
\(x,y,z\) is even.

We shall use \(A=B+C\) with any one of the three powers, up to sign,
on the left. We call \(A\) the measured term. Let \(+\) and \(-\)
denote the two embeddings of \(K\) into \(\mathbb R\), with
\(\pi_+>0\). For each embedding \(\sigma\) put
\(M_\sigma=\max\{|\sigma A|,|\sigma B|,|\sigma C|\}\). We write
\[
  H=h(A:B:C)=\frac12\log(M_+M_-),\qquad
  L_T=\frac12\log|\N(T)| \quad (T=A,B,C).
\]
Here and below logarithms are natural. The equality for the
absolute logarithmic projective height follows from primitivity.

\begin{lemma}\label{lem:common}
We have \(L_T\le H\) for each term \(T\), and we can choose \(A\)
so that \(L_A\ge H-\log2\).
\end{lemma}
\begin{proof}
The first assertion follows from the definition of \(M_\sigma\).
By the triangle inequality at least two terms have absolute value
at least \(M_\sigma/2\) at each \(\sigma\). The corresponding two
sets of indices have a common element. Multiplying the two
inequalities for this element gives the result.
\end{proof}

\subsection{The twelve points}
Let \(i^2=-1\), let \(\zeta\) be a primitive third root of unity and
put \(\rho=\zeta-\zeta^2\), so that \(\rho^2=-3\).
Following~\cite[\S3]{B}, we consider
\begin{equation}\label{eq:cover}
 t^4=-B/C,\qquad U^3=i\frac{1+t}{1-t},\qquad
 L(U)=(1-U,\zeta-\zeta^2 U),\qquad P_U=[L(U)].
\end{equation}
There are four choices for \(t\) and three choices for \(U\) for
each \(t\). Indeed \(t^4\ne0,1\), since \(ABC\ne0\).
In particular \(t\notin\{0,\pm1,\pm i\}\), \(U\ne0\) and \(U^3\ne\pm1\).

The following observation allows us to use a comparison proved
in the course of the work on Beal's equation over the Gaussian
integers~\cite{Li,GB}. In that comparison one needs to restrict
the possible residue classes of a prime from the action of its
Frobenius on a point. We give the argument over \(K\), since the
quotient \(-B/C\) need not be rational.

\begin{lemma}\label{lem:split}
Put \(s=(\zeta-\zeta^2 U)/(1-U)\). Then \(\Q(s)\) contains
a square root of one of \(-3,2,3,6\). In particular \(P_U\) is
not rational. Let \(E/\Q\) be a finite Galois extension containing
the data in \eqref{eq:cover} and a primitive \(24\)th root of unity.
For each conjugate \(s'\) of \(s\), there is a set of four classes
in \((\Z/24\Z)^\times\) which contains \(\ell\bmod24\) whenever
\(v\mid\ell\) is unramified, \(\ell>3\) and \(\Frob_v(s)=s'\).
\end{lemma}
\begin{proof}
Write \(V=U^3\), \(f=-1-2s\), \(z_0=s^2+s+1\), and put
\[
              c=\frac{f(f^2-z_0)(f^2-3z_0)}{z_0^3}.
\]
If \(a=\zeta-s\) and \(b=\zeta^2-s\), then \(a=Ub\),
\(a-b=\rho\), \(a+b=f\) and \(ab=z_0\ne0\).
Factoring \(a^6-b^6\) gives
\[
     \rho c=V-V^{-1}=2i\,\frac{1+t^2}{1-t^2}.
\]
Thus \(c\ne0\). A second application of the same change of
variable gives
\[
   e=\frac{-3c^2-4}{4c}=i\rho\,\frac{1+t^4}{1-t^4}.
\]
Both \(c\) and \(e\) belong to \(\Q(s)\). Write
\((1+t^4)/(1-t^4)=a_0+b_0\pi\) with \(a_0,b_0\in\Q\).
If \(a_0b_0\ne0\), then
\[
                 \pi=\frac{e^2-3(a_0^2+2b_0^2)}{6a_0 b_0}.
\]
If \(b_0=0\) and \(a_0\ne0\), then \((e/a_0)^2=3\). If \(a_0=0\)
and \(b_0\ne0\), then \((e/b_0)^2=6\). Finally, if \(e=0\),
then \((3c/2)^2=-3\).

Let \(\xi\) denote the square root obtained above. Each of these
quadratic fields is contained in \(\Q(\zeta_{24})\).
For \(s'=\tau s\), take the classes \(a\) for which the automorphism
\(\zeta_{24}\mapsto\zeta_{24}^a\) sends \(\xi\) to \(\tau\xi\).
This is independent of the choice of \(\tau\), as \(\xi\in\Q(s)\).
Restriction to \(\Q(\xi)\) is surjective, so there are four such
classes. The assertion now follows from the action of arithmetic
Frobenius on \(\zeta_{24}\).
\end{proof}

\subsection{Local coordinates}
Fix a finite Galois extension \(E/\Q\) containing \(K\), all the
points above, and the roots of unity of order \(24\). We may enlarge
\(E\) whenever necessary. At a finite place \(v\mid\ell\) put
\[
             v(\ell)=1,\qquad
             n_v=\frac{[E_v:\Q_\ell]}{[E:\Q]} .
\]
We use the same letter for the extension of the valuation to
\(\mathbb C_\ell\) and put \(v(0)=+\infty\).
For a row \(y=(y_0,y_1)\ne0\) we use the norm and height
\begin{align*}
  \norm{y}^2&=\frac{|y_0|^2+|y_1|^2+|y_0+y_1|^2}{\sqrt3},\\
  h_G([y])&=\frac1{[E:\Q]}\sum_{\sigma:E\hookrightarrow\mathbb C}
        \log\norm{\sigma y}
        -\sum_{\ell}\sum_{v\mid\ell}n_v\min_j v(y_j)\log\ell.
\end{align*}
The Gram matrix has determinant one. The product formula gives
independence of the choice of \(y\).

Complete a primitive row \(\alpha\in\Z^2\) to a basis
\((\alpha,\beta)\) of determinant one. If \(P=[y]\) and
\(\det(y,\beta)\ne0\), write
\[
             y=\det(y,\beta)(\alpha+s_v\beta),\qquad
             s_v=\frac{\det(\alpha,y)}{\det(y,\beta)}.
\]
We choose this basis so that \(v(s_v)\ge0\). When we use a positive
weight, \(\alpha\) represents one of the six points \(P_\omega\)
with \(\omega^6=1\). We say that the point has type \(j\) if
\(\omega^3=(-1)^j\), \(j=0,1\). Up to sign the primitive rows and
their heights \(S_j=\log\norm{\alpha}\) are
\[
\begin{array}{ccl}
 j&\alpha&S_j\\ \midrule
 0&(0,1),\ (1,0),\ (1,-1)&\tfrac14\log(4/3)\\
 1&(2,-1),\ (1,-2),\ (1,1)&\tfrac14\log12 .
\end{array}
\]
We call the flags of type \(0\) short and those of type \(1\) long.
At weight zero we allow any integral coordinate as above.

We recall the first order estimates in the form used in~\cite{GB}.
Consider any map \(\partial:\overline{\Q}_\ell\longrightarrow\mathbb C_\ell\)
such that
\begin{align}
 v\big(\partial(a+b)-\partial a-\partial b\big)&\ge\min\{v(a),v(b)\},
 \notag\\
 v\big(\partial(ab)-a\partial b-b\partial a\big)&\ge v(a)+v(b).
 \label{eq:jet}
\end{align}
For \(a\ne0\) put \(\partial\log a=\partial a/a\).
\begin{lemma}\label{lem:derivative}
For every \(\partial\) satisfying \eqref{eq:jet} the logarithmic
derivative rules for products, quotients and integral powers hold
modulo \(\OO_{\mathbb C_\ell}\). If \(P\in\Z[X_1,\ldots,X_k]\) and
\(P(a_1,\ldots,a_k)=0\) with all \(a_j\) integral, then
\[
            \sum_{j=1}^k\frac{\partial P}{\partial X_j}
                       (a_1,\ldots,a_k)\,\partial a_j
                       \in\OO_{\mathbb C_\ell}.
\]
\end{lemma}
\begin{proof}
Taking \(a=b=0\) and then \(a=b=1\) in the product rule gives
\(\partial0=0\) and \(v(\partial1)\ge0\). The sum rule gives
integrality for the derivative of every integer. Dividing the
second relation in \eqref{eq:jet} by \(ab\ne0\) and applying it also
to \(a\cdot a^{-1}\) proves the logarithmic rules. For the last
assertion we apply both relations successively to the monomials
and their sum. Since all arguments are integral, every error
term is integral.
\end{proof}

\subsection{The spectral comparison}

We use just the profile of order two on \([1,4)\). Its mass is
\(R_0=2\int_1^4 dz/z^2=3/2\). We give the precise form of the
comparison since we shall use different weights at the primes above
\(2\) and \(3\). Write
\[
  \Phi_X=\frac{69\log2-7\log3-15\log5
       -9(\gamma_{\rm E}+\log(2\pi_{\rm circ}))}{18},
\]
where \(\gamma_{\rm E}\) is Euler's constant and \(\pi_{\rm circ}\)
denotes the circle constant.

\begin{proposition}\label{prop:localtest}
Fix one of the points \(P_U\) in \eqref{eq:cover}. At each \(v\mid\ell\)
choose an integral coordinate \(s_v\) as above and real numbers
\(c\ge0\), \(d\le c\) such that
\[
           v(s_v)\ge c,\qquad v(\partial s_v)\ge d
\]
for every \(\partial\) satisfying \eqref{eq:jet}. We may take for
\(g_v\) any lower bound for one of the following quantities.
\begin{enumerate}
\item[\upshape(i)] At a flag of type \(j\), with \(w\ge0\), take
\begin{equation}\label{eq:gain}
 J_j(c,d,w)=\frac23\left(\int_1^4
              \min\{wz,d,2c-wz\}\frac{dz}{z^2}-S_jw\right).
\end{equation}
For \(w=0\) we may use any of the integral coordinates.
\item[\upshape(ii)] If \(\ell=2,\ w=0\) and \(d=-b\le0\), take
\(\mathcal O_2(b)=\min\{0,1/3-b/2\}\).
\item[\upshape(iii)] If \(\ell=3,\ w=0\) and \(d=-1/2\), take
\(-5/36\).
\end{enumerate}
Suppose that the \(g_v\) and weights vanish outside a finite set.
Then
\begin{equation}\label{eq:spectral}
 \sum_\ell\sum_{v\mid\ell}n_v g_v\log\ell
               \le h_G(P_U)+\Phi_X,\qquad \Phi_X<-0.31891 .
\end{equation}
\end{proposition}

\begin{proof}
We give the deduction from the order two comparison of~\cite{GB}
with the change in its splitting hypothesis made in~\cite{Data}.
We spell out this change, the normalizations and the passage to
arbitrarily small error. The comparison for the three local tests
is all that we use from the spectral theory of~\cite{AH,B}.

Put \(y=L(U)\). In the notation of~\cite{GB}, the local condition
\(\mathrm{Quote}(X,y,v,g_v\log\ell)\) requires a nonzero pivot
\(\det(y,\beta)\), the two bounds on the slope in the statement and
one of the three estimates for \(g_v\). Indeed, the local value in
this condition is divided by \(\log\ell\). The first estimate is
the isolated integral of~\cite[\S4]{B}, with \(z=\exp(t)\).
For the other two estimates the contribution from
two frequencies in ratio \(\ell\), at weight zero and with
\(d=-b\), is bounded below by
\[
        P_\ell(b)=\min\{0,(2-(\ell+1)b)/\ell\}
\]
before integration and division by \(R_0\), as in~\cite[Lemma~5.2]{B}.
At \(2\) the lower frequencies have measure \(1/2\) for \(dz/z^2\).
At \(3\) the paired lower frequencies have measure \(1/4\), and
\([4/3,3)\) has measure \(5/12\). The two bounds are therefore
\[
       \frac{P_2(b)}{2R_0}=\mathcal O_2(b),\qquad
       \frac{P_3(1/2)/4-(5/12)(1/2)}{R_0}=-\frac5{36}.
\]
These are precisely the alternatives in \file{SmallPrimes.lean}
of~\cite{GB}. In particular one takes a single choice at each place.

The global input we use is the following consequence of
\file{Realization.suffices\_bound} and \file{Completion.mark\_bound}
in the modified development. For each integer \(D\ge1\) and
\(\varepsilon>0\) there is a prime \(M\) with the following property.
Let \(F/\Q\) be a totally imaginary Galois extension of degree at
most \(DM\) containing a primitive \(M\)th root of unity, a primitive
third root of unity and a square root of \(2\). Let the first
coordinate of \(y\) be nonzero, and suppose that its slope is
irrational and satisfies the following condition. For some
integer \(m\), to each conjugate of the slope we can attach at most
\(\varphi(m)/2\) invertible classes modulo \(m\), containing the
class of \(\ell\) for the Frobenius image of the slope at all but
finitely many places \(v\mid\ell\). For the local estimates above,
the comparison gives
\begin{equation}\label{eq:epsilon}
   \sum_{\ell}\sum_{v\mid\ell}n_v g_v\log\ell
          \le \tfrac12\mathrm{ht}(\mathrm{hex},y)+\Phi_X+\varepsilon .
\end{equation}
Here the height in \file{Window.lean} uses the logarithm of the
squared norm, so that its half is \(h_G([y])\).

In the original comparison a prescribed rational function of the
slope was used to produce a quadratic element. In the notation of
Lemma~\ref{lem:split}, when \(a_0b_0\ne0\) the square of \(e\)
is irrational, and so is the square of \(c\). Indeed \(c^2\in\Q\)
would give \(e^2\in\Q\). Instead we use the residue classes of
Lemma~\ref{lem:split} directly. In \file{Neutral.lean} the deduction
of the classes from the prescribed function is replaced by the
classes themselves. The estimate for each set of classes in
\file{ShortRows.lean} uses only the bound on its cardinality.
The exceptional places are added to the finite set used in that
estimate. The local conditions in \eqref{eq:epsilon} are still
imposed at every finite place. The two other changes, in
\file{GraphTest.lean} and \file{ClosePrime.lean}, pass this
hypothesis to the comparison. The cube root of unity and
\(\sqrt2\) used in the archimedean argument are retained.
The Lean sources of~\cite{Data} include these changes.

For the constant, put \(f(x)=x\log x\) and
\(\Gamma=\gamma_{\rm E}+\log(2\pi_{\rm circ})\).
The diagonal and reflected terms of~\cite[\S4.2]{B} are
\[
 \begin{aligned}
 C_P&=2\{f(1)-f(1/4)-f(3/4)-(3/4)\Gamma\},\\
 D_+&=f(2)-2f(5/4)+f(1/2).
 \end{aligned}
\]
The only scalar contacts come from \(\ell=2,3\), with values
\(C_\ell=4(\ell^{-1}-1/4)\log\ell\). Write \(C_\ell=0\) otherwise
and put \(C^0=\log2+(\log3)/3\).

We explain how stability enters the comparison. Write \(\ell_v\)
for the residue characteristic at \(v\). For each local
test, \file{Column.one\_charge} in~\cite{GB} supplies a flag
\(\alpha_v\) and a weight \(w_v\) for the local value
\(R_0g_v\log\ell_v-C_{\ell_v}/2\). The weights may be taken
to vanish almost everywhere, as in \file{Completion.mark\_bound}.
Put
\[
 W=\sum_v n_vw_v\log\ell_v,\qquad
 W_\alpha=\sum_{v:\,\alpha_v=\pm\alpha}n_vw_v\log\ell_v .
\]
If
\(2W_\alpha-W<R_0\) for every primitive row \(\alpha\), apply
\file{Realization.suffices\_bound} with error \(R_0\varepsilon\)
to these local values. This gives
\[
 R_0\sum_v n_vg_v\log\ell_v-\frac{C^0}2
      \le R_0 h_G(P_U)+\frac{C_P+D_+}2+R_0\varepsilon .
\]
Since \((C_P+D_++C^0)/(2R_0)=\Phi_X\), we obtain \eqref{eq:epsilon}.

Suppose now that \(2W_\alpha-W\ge R_0\) for some \(\alpha\).
Write \(S=\log\norm{\alpha}\), and let
\(c_v=\big(v(\det(\alpha,y))-\min_j v(y_j)\big)\log\ell_v\).
The determinant is nonzero by Lemma~\ref{lem:split}. The product
formula and Hadamard's inequality for the determinant one metric give
\(\sum_v n_v c_v\le h_G(P_U)+S\).
Let \(\epsilon_v=1\) if \(\alpha_v=\pm\alpha\) and \(-1\) otherwise.
The single column estimate \file{Mass.column\_bound} in
\file{Stability.lean} of~\cite{GB} gives
\[
 R_0 g_v\log\ell_v
 \le C_{\ell_v}+R_0c_v-(\log4+S)\epsilon_v w_v\log\ell_v .
\]
Since \(S\ge0\), summation gives
\[
       \sum_v n_vg_v\log\ell_v
       \le h_G(P_U)+C^0/R_0-\log4
       < h_G(P_U)-0.6800 .
\]
This proves the required estimate also at equality.

Take \(D=[E:\Q]\) and \(F=E(\zeta_M)\). Then
\([F:\Q]\le D(M-1)\), and Lemma~\ref{lem:split} applies over \(F\).
Above each place of \(E\) retain the same coordinate and the
same gain. Any two choices of local embedding inducing this place
differ by an automorphism over \(\Q_\ell\). Conjugation by this
automorphism preserves \eqref{eq:jet}, so the local bounds hold
for either choice. The sum of the local weights \(n_v\) above a place
equals its original weight, and the absolute height is unchanged.
Thus both quantities to be compared are independent of \(M\).
Letting \(\varepsilon\) tend to zero in \eqref{eq:epsilon} gives
\eqref{eq:spectral}. For the numerical bounds
\(-0.32<\Phi_X<-0.31891\), it suffices to use
\[
 \sum_{k=1}^{512}\frac1k-\log512-\frac1{1024}
      \le\gamma_{\rm E}<\sum_{k=1}^{512}\frac1k-\log512
\]
and Machin's formula for \(\pi_{\rm circ}\), as in
\file{bounds.py} of~\cite{Data}.
\end{proof}

\subsection{Averaging over the fibre}
For each fixed embedding, a bar denotes the mean over the twelve
choices in \eqref{eq:cover}. At a finite place \(v\mid\ell\) put
\[
 \delta_v=
 \begin{cases}
  \dfrac{\min\{v(1+t),v(1-t)\}-\min\{0,v(t)\}}3&\ell=2,\\[5pt]
  \min\{1/2,\max\{0,v(1-U)\}\}&\ell=3,\\
  0&\ell>3 .
 \end{cases}
\]
We make a choice of \(g_v\) in Proposition~\ref{prop:localtest}
for each \(P_U\). For a real number \(g>0\) write
\[
                \lambda_v=g\,v(A)-\overline{g_v+\delta_v}.
\]
We shall refer to \(\lambda_v\) as the loss at \(v\) for the
rate \(g\).

\begin{proposition}\label{prop:height}
For any choice of the measured term \(A\) we have
\begin{equation}\label{eq:height}
   gL_A<\frac H{12}+0.368+\frac14\log3-0.31891+
           \sum_\ell\sum_{v\mid\ell}n_v\lambda_v\log\ell .
\end{equation}
\end{proposition}

\begin{proof}
We give the averaging argument of~\cite[(4.6)]{B} for the two
real places of \(K\). Choose \(\mu\) with \(\mu^3=1-t\) and use
the row \(\mu L(U)\). Since
\(\zeta-\zeta^2U=\zeta^2(1-U)+\rho\), the minimum valuation
of its two entries is
\[
     \frac{v(1-t)}3+\min\{v(1-U),v(\rho)\}
       =\frac13\min\{0,v(t)\}+\delta_v
       =-\frac{v(C)}{12}+\delta_v .
\]
For the first equality use \(3v(U)=v(1+t)-v(1-t)\) and
\(v(\rho)=v(3)/2\). At odd primes the minimum of \(v(1+t)\) and
\(v(1-t)\) is \(\min\{0,v(t)\}\). The last equality follows
from the coprimality of \(B,C\).

At an infinite place the coefficient rows of \(L(U)\) are
orthogonal and have squared norm \(\sqrt3\). Thus
\[
        \norm{\mu L(U)}^2=\sqrt3\left(|1+t|^{2/3}+|1-t|^{2/3}\right).
\]
The term from \(C\) at the finite places contributes \(L_C/12\).
We distribute this contribution over the two real places of \(K\).
For either embedding \(\sigma\), write
\[
           (a,b,c)=\frac{1}{M_\sigma}
                (|\sigma A|,|\sigma B|,|\sigma C|).
\]
After taking out \(\log M_\sigma/12+(\log3)/4\), the contribution
at this embedding is the mean of
\(\tfrac12\log\big(c^{1/6}(|1+t|^{2/3}+|1-t|^{2/3})\big)\).
For each extension of \(\sigma\) to \(E\), the four values of \(t\)
run through all fourth roots of \(-\sigma B/\sigma C\), each with
three choices of \(U\). The expression for the norm is independent
of the choice of cube root and of the images of \(i\) and \(\zeta\).
Thus we may take the average over the whole fibre even when the
twelve points form more than one Galois orbit.

Let \(Z(w)\) be the positive root of
\(Z^3-3wZ=2(\sqrt b+\sqrt c)\). Cubing the quantity inside the
logarithm gives this equation with \(w=(c|1-t^2|^2)^{1/3}\).
The two values of \(c|1-t^2|^2\), counted with multiplicity, have
sum \(2(b+c)\) and product \(a^2\). Thus the mean in question is
\[
       \frac14\log\big(Z(x_+^{1/3})Z(x_-^{1/3})\big),
       \qquad x_\pm=b+c\pm\sqrt{(b+c)^2-a^2}.
\]
Since the three numbers are real before taking absolute values,
the largest magnitude is the sum of the other two.
We recall the estimate in~\cite[Lemma~7.2]{B}.
If \(a=1\), then \(x_+=x_-=1\) and \(Z(1)<2.087\), since
\(2(\sqrt b+\sqrt c)\le2\sqrt2\). Otherwise
\(\{b,c\}=\{1,v_0^4\}\), where \(v_0=(1-a)^{1/4}\).
The two roots are \(2(1+v_0^2)^{1/3}\) and
\((1+v_0)^{2/3}+(1-v_0)^{2/3}\), as is seen by cubing.
Put
\[
      h_0=\left(\frac{1-v_0}{1+v_0}\right)^{1/3},\qquad
      w=\frac{h_0}{1+h_0^2},\qquad d=1-3w^2+2w^3.
\]
The cube of the product of the two roots is
\(64(1-3w^2)/d^2<80\). Indeed,
\[
 5d^2-4(1-3w^2)
   =5(d-2/3)^2+\frac49\big((30w+6)(w-2/5)^2+1/25\big)>0 .
\]
In both cases the mean is less than \(0.368\). Consequently
\[
     \overline{h_G(P_U)}
       <\frac H{12}+\frac14\log3+0.368
        -\sum_\ell\sum_{v\mid\ell}n_v\overline{\delta_v}\log\ell .
\]
Averaging \eqref{eq:spectral} and using
\(\sum_\ell\sum_{v\mid\ell}n_v v(A)\log\ell=L_A\)
now gives \eqref{eq:height}.
\end{proof}
\section{Local estimates and height bounds}\label{sec:local}

We first keep the choice of \(A\) arbitrary. This will enable us to
bound the norms of the three terms separately. If the exponent of
\(A\) is at least \(h\), where \(4\le h\le7\), we take \(g=g_h\) in
\eqref{eq:height}, with
\begin{equation}\label{eq:localrates}
 (g_4,g_5,g_6,g_7)=(0.10729,0.11056,0.11230,0.11337).
\end{equation}
We use the local calculations of~\cite[\S\S5--6]{B} and
\cite[Propositions~2.2--2.4]{Acker}. In particular, the local fields
in~\cite[Proposition~2.4(c)]{Acker} include \(\Q_2(\sqrt2)\). We give
the details for our choice of weights, keeping track of the valuation
of the even term.

\subsection{The choice of coordinates}

Fix \(v\mid\ell\), where \(\ell\) is a rational prime. In the
applications of Proposition~\ref{prop:localtest}, all the estimates
below hold for every \(\partial\) as in Lemma~\ref{lem:derivative}.
We write \(\partial\log a=(\partial a)/a\) for \(a\ne0\). The
logarithmic rules for products and quotients hold modulo integral
elements. In particular, if \(v(\partial\log a)\ge-b\) for some
\(b\ge0\), then \(v(\partial a)\ge v(a)-b\), even when the latter
bound is positive.

At weight zero, take \(V=U\) or \(1/U\) so that \(v(V)\ge0\).
We use the row \(L(V)\) or \(V L(1/V)\), respectively. If \(\ell\ne3\),
the coefficient matrix has determinant \(\rho=\zeta-\zeta^2\), up to
sign, which is a unit. Also \(\partial\zeta\) is integral by the
relation \(\zeta^2+\zeta+1=0\). One of the two entries of the row
is a unit. Dividing the other entry by this one and choosing the
sign to give a basis of determinant one, we obtain a parameter \(s\)
with
\[
 v(s)\ge0,\qquad v(\partial s)\ge\min\{0,v(\partial V)\}.
\]
At \(\ell=3\), we have \(v(\rho)=1/2\) and
\(v(\partial\zeta)\ge-1/2\), since \(2\zeta+1=\rho\).
If \(V\) does not reduce to \(1\), the first entry is a unit.
The ratio of the second entry to the first is
\[
 \zeta^2+\frac{\rho}{1-V}\quad\text{or}\quad
 \zeta+\frac{\rho}{V-1},
\]
respectively. Applying the quotient rule with a unit denominator
and using \(v(\partial\rho)\ge-1/2\), we get
\begin{equation}\label{eq:threechart}
             v(\partial s)\ge\min\{-1/2,v(\partial V)+1/2\}.
\end{equation}

For the chart at a flag write \(L(\omega)=k\alpha\), where
\(\omega^6=1\) and \(\alpha\) is a primitive integral row. Choose
\(\beta\) with \(\det(\alpha,\beta)=1\). Put
\(P=\det(L(U),\beta)\) and \(\kappa=\det((-1,-\zeta^2),\beta)\).
Taking determinants gives
\begin{equation}\label{eq:flagformula}
 P=k+\kappa(U-\omega),\qquad
 s=\frac{\det(\alpha,L(U))}{P}=\frac{\rho(U-\omega)}{kP}.
\end{equation}
Here \(f=v(k)\) is zero except at \(3\) on a short flag, where
\(f=1/2\), by the content of \(L(\omega)\). We shall use this
formula when \(v(U-\omega)>f\), so that \(v(P)=f\). By choosing
an entry of \(\alpha\) which is a unit at \(v\), we see that
\(\partial k\) and \(\partial\kappa\) are integral away from \(3\)
and have valuations at least \(-1/2\) at \(3\).

\subsection{Increments}

Write \(J_j(c,d,w)\) for the isolated gain in \eqref{eq:gain} at a flag of height \(S_j\).
We use \(j=0\) for a short flag and \(j=1\) for a long flag. If
\(w>0\) and
\[
                  1\le d/w\le(2c-d)/w\le4,
\]
the three successive values of the integrand before multiplication
by \(dz/z^2\) are \(wz,d,2c-wz\). Integrating gives
\begin{equation}\label{eq:localintegral}
 J_j(c,d,w)=\frac23\left[
 w\left(2+\log\frac{d(2c-d)}{4w^2}-S_j\right)-\frac c2\right].
\end{equation}
This includes the case \(c=d\), in which the middle interval has
length zero.

Put \(a_0=0.48\), \(a_1=0.37\) and \(T_X=0.1162675\). For \(b\ge0\)
we have
\begin{equation}\label{eq:localincrement}
 J_j(c+b,d+b,w+a_jb)\ge J_j(c,d,w)+bJ_j(1,1,a_j).
\end{equation}
Indeed the minimum of linear forms is superadditive and the flag
charge is linear. By \eqref{eq:localintegral},
\[
 J_0(1,1,a_0)>0.309778,\qquad J_1(1,1,a_1)>0.155309.
\]
Thus, when each flag type accounts for a quarter of the fibre,
the increase in the mean is at least \(bT_X\).
Notice that \(T_X>g_h>1/12\) for each \(h\) in \eqref{eq:localrates}.

\subsection{The odd primes}

\begin{lemma}\label{lem:oddloss}
Let \(v\mid\ell\) with \(\ell\) odd, and let the exponent of \(A\)
be at least \(h\). At rate \(g_h\) we may take
\[
 \lambda_v\le
 \begin{cases}
   0&\text{if }\ell>3,\\
   5/36&\text{if }\ell=3.
 \end{cases}
\]
If \(v(A)=m>0\), the same bounds hold on increasing the target
\(mg_h\) to \(hg_h+(m-h)T_X\).
\end{lemma}

\begin{proof}
Since \(\ell\) is unramified in \(K\), every positive valuation of
a term is at least four. The equations for \(\pi=\sqrt2\) and \(i\)
give integral \(\partial\pi\) and \(\partial i\). Each element of
\(K\) integral at \(v\) is a quotient of elements of \(\Z[\pi]\)
with unit denominator. It therefore has integral derivative.
Writing \(x=\ell^n a\) with \(a\) a unit at \(v\) gives
\[
             v(\partial\log x)\ge-1\qquad(x\in K^\times).
\]

Suppose first that \(v(A)=0\). If \(B,C\) are units, then \(t\)
is a unit and \(t^4\not\equiv1\) in the residue field. Thus \(t\)
avoids \(1,-1,i,-i\) on reduction. The equation for \(t\) gives
integral \(\partial t\), and \(U^3=i(1+t)/(1-t)\) is a unit with
integral derivative. If one of \(B,C\) has valuation \(m>0\), take
\(T=t\) or \(1/t\), respectively. Then \(v(T)=m/4\) and \(T^4\in K\).
Since \(4\) is a unit,
\[
              v(\partial T)\ge m/4-1\ge0.
\]
In this case \(U^3=\pm i(1+T)/(1-T)\) is again a unit with integral
derivative. For \(\ell>3\) this gives integral \(\partial U\) and
the isolated test at weight zero gives \(g_v=0\).

At \(3\) the residue field of \(K\) is \(\F_9\). When \(t\) is a
unit, \(U^3\equiv1\) would imply \(t\equiv-i\), which we have
excluded. In the other case \(U^3\) reduces to \(\pm i\).
Thus \(U\) does not reduce to \(1\). Since \(v(\partial U)\ge-1\),
\eqref{eq:threechart} gives \(v(\partial s)\ge-1/2\).
The paired test at weight zero gives \(g_v\ge-5/36\). In both
cases \(\delta_v=0\).

Suppose now that \(v(A)=m>0\). Then \(m\ge h\) and
\(t^4-1=-A/C\). The four roots of \(X^4-1\) are distinct on
reduction. For each \(a\in\{1,-1,i,-i\}\) there is one \(t\) with
\(v(t-a)=m\). Since \(\partial t\) is integral, the other three
factors of \(t^4-1\) are units with integral derivatives. The
logarithmic rule gives \(v(\partial\log(t-a))\ge-1\).
For \(a=1,-1\) choose \(V=1/U,U\), respectively. Then
\[
       v(V)=m/3,\qquad v(\partial V)\ge m/3-1-v(3).
\]
These branches account for half of the fibre. In the coordinate
charts above we obtain \(g_v=0\) for \(\ell>3\) and \(g_v\ge-5/36\)
for \(\ell=3\), with \(\delta_v=0\).

For \(a=\epsilon i\), where \(\epsilon=\pm1\), we have
\[
 U^3+\epsilon=(i-\epsilon)\frac{t-\epsilon i}{1-t}.
\]
The right hand side has valuation \(m\) and logarithmic derivative
of valuation at least \(-1\). If \(\ell>3\), the three roots of
\(\omega^3=-\epsilon\) are distinct on reduction. Exactly one
satisfies \(v(U-\omega)=m\). The other two factors of
\(U^3+\epsilon\) are units with integral derivatives, since
\(\partial U\) is integral. Hence \(v(\partial\log(U-\omega))\ge-1\).
In \eqref{eq:flagformula} the factors \(\rho,k,P\) are units with
integral derivatives, so we may take
\[
                   c=m,\qquad d=m-1,\qquad \delta_v=0 .
\]

It remains to consider these two branches at \(3\). Write
\(\eta=-\epsilon=(-1)^j\) and \((\eta U)^3=1+q_0\). Thus
\(v(q_0)=m\) and \(v(\partial\log q_0)\ge-1\).
As in~\cite[Lemma~6.3]{B}, we solve
\[
             X^3-\rho X^2-X=q_0/\rho^3 .
\]
The reduction has derivative \(-1\). The root lifting \(0\) has
valuation \(m-3/2\), since \(X^2-\rho X-1\) is a unit there.
The three cube roots are \(U=\omega(1+\rho X)\) with
\(\omega^3=\eta\). In particular \(v(U-\omega)=m-1\).

To bound the derivative, note that \(v(\partial\log\rho)\ge-1\).
The right hand side of the equation for \(X\) has integral
derivative, since its valuation is \(m-3/2\) and the valuation
of its logarithmic derivative is at least \(-1\).
The polynomial rule gives \(v(\partial X)\ge-1/2\). The unit
\(X^2-\rho X-1\) has derivative of valuation at least \(-1/2\),
so factoring out \(X\) gives \(v(\partial\log X)\ge-1\).
It follows from \(U-\omega=\omega\rho X\) that
\(v(\partial\log(U-\omega))\ge-1\).
In \eqref{eq:flagformula} we have \(v(k)=v(P)=f=(1-j)/2\).
Both \(\partial k\) and \(\partial P\) have valuation at least
\(-1/2\), so their logarithmic derivatives have valuation at least
\(-1\). We obtain
\[
 c=m-\tfrac12-2f=m-\tfrac32+j,\qquad
 d=c-1,\qquad \delta_v=f .
\]

Each of the two flag types occurs on a quarter of the fibre.
Start at \(m=h\), using \(c=h\) for \(\ell>3\) and
\(c=h-3/2+j\) for \(\ell=3\), with \(d=c-1\) in both cases.
The last two columns below give strict lower bounds for
\(J_j=J_j(c,d,w_j)\) before the content correction.
\[
\begin{array}{cc|cc|cc}
 h&\ell&w_0&w_1&J_0&J_1\\ \hline
 4&>3&1.87&1.42&1.157454&0.559256\\
 4&3 &1.1&1.21&0.640221&0.472162\\
 5&>3&2.363&1.795&1.483960&0.727292\\
 5&3 &1.618&1.608&0.990420&0.644008\\
 6&>3&2.85&2.17&1.804740&0.890970\\
 6&3 &2.12&1.98&1.321660&0.809520\\
 7&>3&3.342&2.539&2.122326&1.052235\\
 7&3 &2.609&2.354&1.644864&0.971840
\end{array}
\]
Both breakpoints lie in \((1,4)\) in each row. To verify the
entries by \eqref{eq:localintegral}, we extract powers of two
from the arguments of the logarithms. For \(1\le x\le2\), putting
\(y=(x-1)/(x+1)\) gives
\begin{equation}\label{eq:locallog}
 0\le\log x-2\sum_{k=0}^{15}\frac{y^{2k+1}}{2k+1}
       \le\frac{2y^{33}}{33(1-y^2)} .
\end{equation}
The same calculation gives the bounds in the increment estimate.
The files \file{bounds.py} and \file{verification/integrals.py}
in~\cite{Data} give two rational computations of these estimates.

For \(\ell>3\) the table gives \((J_0+J_1)/4>hg_h\). At \(3\)
the loss on the half above \(1,-1\) contributes at most \(5/72\)
and the correction on the short quarter contributes \(1/8\)
to the mean gain. Each row for \(3\) gives
\[
             hg_h+\frac5{72}-\frac18-\frac{J_0+J_1}{4}
                   <\frac5{36}.
\]
For \(m>h\) take \(w_j+(m-h)a_j\) on the two quarters.
Equation~\eqref{eq:localincrement} increases the mean gain by
at least \((m-h)T_X\), proving both assertions.
\end{proof}

\subsection{The prime above two}

The prime \((\pi)\) is totally ramified, with \(v(\pi)=1/2\)
and residue field \(\F_2\). Reducing \(A=B+C\) modulo \(\pi\)
and using primitivity, we find that exactly one term is even.
Write \(m\) for its valuation. Then \(m\in\tfrac12\Z\) and
\(m\ge2\). The unramified hypothesis in~\cite[Lemma~6.2]{B}
does not hold here.

The equations for \(\pi\) and \(i\) give
\[
             v(\partial\pi)\ge-3/2,\qquad v(\partial i)\ge-1.
\]
For \(x\in K\) integral at \((\pi)\), localization gives
\(v(\partial x)\ge-3/2\). For arbitrary \(x\in K^\times\), write
\(x=2^j\pi^\epsilon a\), where \(j\in\Z\), \(\epsilon\in\{0,1\}\)
and \(a\) is a unit at \((\pi)\). Using
\(v(\partial\log2)\ge-1\), we obtain
\begin{equation}\label{eq:dyadiclog}
 v(\partial\log x)\ge-e(v(x)),\qquad
 e(m)=
 \begin{cases}
  3/2&\text{if }m\in\Z,\\
  2&\text{if }m\notin\Z .
 \end{cases}
\end{equation}
For a slope with \(v(\partial s)\ge-b\), \(b\ge0\), the paired
test of Proposition~\ref{prop:localtest} at weight zero gives
\[
        g_v\ge\mathcal O_2(b)=\min\{0,1/3-b/2\}.
\]

\begin{lemma}\label{lem:dyadicodd}
Suppose that \(A\) is odd. Then we may take
\[
       \lambda_v\le\frac12\max\{1,1+e(m)-m/4\}-\frac13 .
\]
In particular the bounds for \(m\ge2,3,4,12\) are respectively
\(41/48,35/48,29/48,1/6\). If \(m\) is an integer the loss is
at most \(2/3\).
\end{lemma}

\begin{proof}
Choose \(T=t\) or \(1/t\) so that \(v(T)=m/4\). Since \(T^4\in K\),
\eqref{eq:dyadiclog} and the logarithmic rule give
\(v(\partial T)\ge m/4-2-e(m)\).
Put \(r_0=U^3=\eta i(1+T)/(1-T)\) with \(\eta=\pm1\).
By Lemma~\ref{lem:derivative},
\begin{equation}\label{eq:dyadicrelation}
 (1-T)\partial r_0-\eta(1+T)\partial i
                 -(r_0+\eta i)\partial T\in\OO_{\mathbb C_2}.
\end{equation}
Here \(1-T\) is a unit, whereas \(r_0+\eta i=2\eta i/(1-T)\)
has valuation one. Since \(3U^2\) is a unit, we obtain
\(v(\partial U)\ge-\max\{1,1+e(m)-m/4\}\). The same bound holds
for the slope in a coordinate chart. Now \(\delta_v=0\), so the
paired test gives the assertion. The bound is nonincreasing
separately on the integers and the strictly half-integral values
of \(m\). Evaluating at the first member of each sequence in
the indicated ranges gives the stated constants.
\end{proof}

\begin{lemma}\label{lem:dyadicsmall}
Suppose that \(A\) is even and \(m<3\). Then we may take
\[
 \lambda_v\le
 \begin{cases}
   2g+1/4&\text{if }m=2,\\
   5g/2+1/3&\text{if }m=5/2 .
 \end{cases}
\]
\end{lemma}

\begin{proof}
Writing \(t=1+\pi z\) in \(t^4=1-A/C\) gives
\[
              z^4+2\pi z^3+3z^2+\pi z=-A/(4C).
\]
The polynomial is monic and integral, so \(z\) is integral. Its
partial derivative in \(z\) is \(\pi t^3\). Treating \(A/(4C)\)
as a single integral element of \(K\), we have
\[
 \pi t^3\partial z+(2z^3+z)\partial\pi+\partial(A/(4C))
                         \in\OO_{\mathbb C_2}.
\]
Thus \(v(\partial z)\ge-2\) and \(v(\partial t)\ge-3/2\).

Put \(Y=(t^2-1)/2\). Since \(Y(Y+1)=-A/(4C)\), both \(Y\) and
\(Y+1\) are integral. For \(m=2\) both are units. For \(m=5/2\)
their valuations are \(0,1/2\) in some order, and \(t\mapsto it\)
interchanges these valuations. In particular
\(v(1-t)+v(1+t)=v(t^2-1)<2\). As \((1-t)+(1+t)=2\), the two
valuations must be equal. Their common value \(b\) is \(1/2\)
when \(m=2\), and is \(1/2\) or \(3/4\) on equal halves of the
fibre when \(m=5/2\).

Now \(r_0=U^3\) is a unit. In \eqref{eq:dyadicrelation} take
\(T=t\) and \(\eta=1\). Since \(v(r_0+i)=1-b\), division by
\(1-t\) gives
\[
 v(\partial r_0)\ge
        \min\{-b,-1,-3/2+1-2b\}=-1/2-2b .
\]
The term \(-b\) comes from the integral error in
\eqref{eq:dyadicrelation}. The bound passes to \(\partial U\)
and to the coordinate slope. Since \(\delta_v=b/3\), we have
\[
 g_v+\delta_v\ge\mathcal O_2(1/2+2b)+b/3=1/12-2b/3 .
\]
This gives \(-1/4\) at \(b=1/2\) and \(-5/12\) at \(b=3/4\).
Taking the mean gives the lemma.
\end{proof}

\begin{lemma}\label{lem:dyadiclarge}
Suppose that \(A\) is even and \(m\ge3\). Then we may take
\begin{equation}\label{eq:dyadicthree}
 \lambda_v\le3g+\tfrac13-(m-3)(T_X-g)
                     -\tfrac1{12}\mathbf1_{m\ge4}.
\end{equation}
For \(m\ge4\) we may also take
\begin{equation}\label{eq:restart}
 \lambda_v\le4g-(m-4)(T_X-g)-\tfrac14\mathbf1_{m\ge7}.
\end{equation}
\end{lemma}

\begin{proof}
We first find a fourth root \(t_0=1+2z\) of \(1-A/C\) by solving
\[
                 z+3z^2+4z^3+2z^4=-A/(8C).
\]
Modulo the maximal ideal the left hand side is \(z+z^2\), with
derivative one. For \(m>3\) lift the root zero. For \(m=3\) lift
either root in the quadratic residue field extension, both being
different from \(0,1\). Thus \(1+z\) and \(1+3z+4z^2+2z^3\)
are units, and \(v(z)=m-3\). The polynomial rule gives
\(v(\partial z)\ge-3/2\). Factoring out \(z\) on the left and
using \eqref{eq:dyadiclog} on the right gives
\(v(\partial\log z)\ge-2\), since the remaining unit has derivative
of valuation at least \(-3/2\).

For \(t=t_0\) take \(V=1/U\) and for \(t=-t_0\) take \(V=U\).
In either case \(V^3=\pm iz/(1+z)\), whence
\[
 v(V)=(m-3)/3,\qquad v(\partial\log V)\ge-2 .
\]
We have \(\delta_v=1/3\). Applying the paired test in a coordinate chart
with \(b=\max\{0,2-(m-3)/3\}\) gives on this half of the fibre
\begin{equation}\label{eq:dyadichalf}
 g_v+\delta_v\ge\mathcal O_2(b)+\tfrac13\ge
 \begin{cases}
  -1/3&\text{if }3\le m<4,\\
  -1/6&\text{if }4\le m<7,\\
   1/3&\text{if }m\ge7 .
 \end{cases}
\end{equation}

For \(t=\epsilon i t_0\), \(\epsilon=\pm1\), we have
\(v(1\pm t)=1/2\) since \(v(1\pm i)=1/2<v(t_0-1)\).
Multiplying out gives
\[
           U^3+\epsilon
             =-2z\,\frac{i(1+z)-\epsilon z}{1+2z(1+z)} .
\]
Both numerator and denominator of the fraction reduce to \(1\)
and have derivatives of valuation at least \(-3/2\). Hence
\[
 v(U^3+\epsilon)=m-2,\qquad
 v(\partial\log(U^3+\epsilon))\ge-2 .
\]
The polynomial rule gives
\(v(\partial U)\ge\min\{0,m-4\}\ge-1\). The three roots of
\(\omega^3=-\epsilon\) have distinct reductions. For exactly one
such root \(v(U-\omega)=m-2\). The other two factors of
\(U^3+\epsilon\) are units with derivatives of valuation at least
\(-1\). Factoring the cubic gives \(v(\partial\log(U-\omega))\ge-2\).
In \eqref{eq:flagformula} the factors \(k,P,\rho\) are units and
their derivatives have valuation at least \(-1\). Thus we obtain
\[
                 c=m-2,\qquad d=m-4,\qquad\delta_v=1/6 .
\]
The factorization preserves the positive lower bound for
\(v(\partial s)\) when \(m>4\). The flag is short for
\(\epsilon=-1\) and long for \(\epsilon=1\).

At \(m=3\) the isolated gain on each of these two quarters is
\(J_j(1,-1,0)=-1/2\). Including the correction \(1/6\) gives
\(-1/3\). For general \(m\ge3\) take \(w=a_j(m-3)\). By
\eqref{eq:localincrement} these quarters add at least
\((m-3)T_X\) to the mean over the full fibre. Combining this
with \eqref{eq:dyadichalf} gives \eqref{eq:dyadicthree}.

For \(m\ge4\) we can instead start at \(m=4\), where
\(J_j(2,0,0)=0\), and take \(w=a_j(m-4)\). Before the increment,
the correction \(1/6\) cancels the possible loss of \(1/6\) on
the first half. For \(m\ge7\) the mean before the increment is
at least \((1/3+1/6)/2=1/4\). This proves \eqref{eq:restart}.
\end{proof}

\subsection{Bounds for the height}

The weights and gains chosen above vanish away from the places
over \(6ABC\). The sum of \(n_v\) over the places above each
rational prime is one. Thus by Lemma~\ref{lem:oddloss} and
\eqref{eq:height}, if \(D\) bounds the loss above two, we have
\begin{equation}\label{eq:localterm}
 gL_A<\frac H{12}+C_0+D\log2,\qquad
 C_0=0.368+\frac7{18}\log3-0.31891 .
\end{equation}
Taking \(A\) as in Lemma~\ref{lem:common}, we obtain
\begin{equation}\label{eq:heightcap}
                 H<\frac{C_0+(D+g)\log2}{g-1/12}.
\end{equation}

\begin{proposition}\label{prop:bounds}
For a primitive solution with nonzero nonunit bases and exponents
at least four, the following hold.
\begin{enumerate}
 \item[(i)] We have \(H<47.70109\) and every exponent is at most \(137\).
 \item[(ii)] If all exponents are at least six, then \(H<36.59\)
 and \(e^{2H}<2^{106}\).
 \item[(iii)] If at least two exponents are at least eight, then
 \(H<40.50\) and \(e^{2H}<2^{119}\).
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemmas~\ref{lem:dyadicodd}--\ref{lem:dyadiclarge}, we may always
take \(D=41/48\), and for \(m\ge3\) we may take \(D=35/48\).
Indeed \(3g_7+1/3<35/48\) and \(T_X>g_7\).
Taking \(g=g_4\) in \eqref{eq:heightcap} gives (i), since a term
of exponent \(n\) has \(L_T\ge(n/2)\log2\) and
\(2\cdot47.70109<138\log2\). If every exponent is at least six
then \(m\ge3\), so \(g=g_6\) and \(D=35/48\) give (ii).

For (iii), if the exponent of \(A\) is at least six, then
\(g=g_6\) and \(D=41/48\) give \(H<39.6\). Otherwise the
exponent of \(A\) is four or five. If \(A\) is odd then
\(m\ge4\) and the loss is at most \(29/48\). If \(A\) is even
then \(m=2,5/2\) or \(m\ge4\). At rate \(g_4\) we may therefore take
\[
       D=0.605>\max\{29/48,2g_4+1/4,5g_4/2+1/3,4g_4\}.
\]
Now \eqref{eq:heightcap} gives \(H<40.50\). All the numerical
comparisons follow from \eqref{eq:locallog}, including
\(2\cdot36.59<106\log2\) and \(2\cdot40.50<119\log2\).
\end{proof}
\section{The first exclusions}\label{sec:first}

We now apply Proposition~\ref{prop:bounds} to the primitive solution
of \eqref{eq:beal}. We may replace \(x^n\) by \((x^{n/d})^d\) for
any divisor \(d\ge4\) of \(n\). This preserves
the prime divisors of the base, the three terms and the height.
The minimal exponents under divisibility are
\begin{equation}\label{eq:first-exponents}
  4,\quad 6,\quad 9,\quad \text{and the primes at least }5.
\end{equation}
Indeed, an exponent with no prime factor greater than \(3\) is
divisible by \(4\), \(6\) or \(9\). We shall sometimes keep a larger
divisor to take advantage of the stronger estimates in
Proposition~\ref{prop:bounds}. In permuting the terms we allow
either sign, so that every exclusion below applies in any ordering.

Our first observation is that two sufficiently large exponents make
it feasible to enumerate pairs of bases up to units. The same argument
works for small heights. For the remaining signatures with two small
exponents we shall first factor the sum or difference of the two
powers. This often gives a much smaller element to enumerate.
The programs and the data for the calculations are given in~\cite{Data}.

\subsection{Representatives modulo units}

Rounding the two coefficients of an element of
\(K\) to the nearest integers gives an error \(\alpha+\beta\pi\)
with \(|\alpha^2-2\beta^2|\le1/2\). Thus \(R\) is norm-Euclidean.
Also \(R^\times=\{\pm u^j\mid j\in\Z\}\). In fact we may multiply
a unit by a sign and a power of \(u\) to put its first conjugate in
\([1,u)\). Its other conjugate has absolute value at most one, so
both coefficients are nonnegative integers. If both were positive,
the first conjugate would be at least \(u\). Only the unit \(1\)
remains.

We call \(w=a+b\pi\in R\setminus\{0\}\) \emph{reduced} if
\begin{equation}\label{eq:first-cone}
          \sqrt{|\N w|}\le w_+<u\sqrt{|\N w|}.
\end{equation}
Each associate class contains exactly one such element. The lower
inequality says that \(w_+\ge |w_-|\), or \(a,b\ge0\). The upper
inequality says that \(w/u=(2b-a)+(a-b)\pi\) fails the same
nonnegativity test. In particular \(0\le a,b\le3\sqrt{|\N w|}\).
If \(w\) is reduced, we have
\[
                  w^e=u^s W,\qquad 0\le s<e,
\]
where \(W\) is reduced. This follows on raising
\eqref{eq:first-cone} to the \(e\)th power.

\subsection{Pairs of powers}

Let \(B_0=2^b\) be an upper bound for \(e^{2H}\). A base with
exponent \(e\) has absolute norm in \([2,B_0^{1/e}]\), so \(e\le b\).
We list all reduced bases in this range for each exponent under
consideration. For two entries with exponents \(e_1,e_2\) write the
corresponding powers as \(u^{s_1}X,u^{s_2}Y\), with \(X,Y\)
reduced. Changing a base by a unit changes the exponent of \(u\) in
its power by a multiple of \(e_1\) or \(e_2\). Thus, up to a common
unit, the third term must be of the form
\begin{equation}\label{eq:first-shift}
 X\pm u^kY,\qquad k\equiv s_2-s_1\pmod{\gcd(e_1,e_2)}.
\end{equation}
Interchanging the entries allows us to assume \(k\ge0\).
We omit equal entries and pairs of even bases by primitivity.

Write \(\overline X\) for the conjugate of \(X\) over \(\Q\), and put
\(a_k+b_k\pi=\overline X u^kY\). The norm in \eqref{eq:first-shift}
is
\[
                 \N X+(-1)^k\N Y\pm2a_k.
\]
Its absolute value must be a power of an integer greater than one,
with exponent that of the third term. Both absolute values of
\(\overline X u^kY\) are at most \(M_+M_-\), since each is a product
of two term magnitudes at different embeddings and the common unit
has absolute norm one. For \(k\ge1\), \eqref{eq:first-cone} gives
\[
   |X_-|u^kY_+\ge X_+u^{-k}|Y_-|.
\]
Indeed \(X_+/|X_-|<u^2\) and \(Y_+/|Y_-|\ge1\).
The left hand side increases by a factor \(u\) at every step.
Thus, as soon as either \(|a_k|\) or \(|b_k|\) exceeds \(B_0\) with
\(k\ge1\), we may stop. At \(k=0\) we need test each unordered pair
only once.

The following are the three calculations in \file{large\_pair.cpp}.
The fourth column counts entries in the list of bases, including
their exponents. The last column counts coprime pairs passing the
norm condition, with either sign and any allowed \(k\).
\begin{center}
\begin{tabular}{@{}cccrr@{}}
\hline
\(b\)& Selected exponents & Third exponent & Entries & Pairs\\
\hline
119 & \(e_1,e_2\ge8\) & \(\ge4\) & \(29\,774\) & 0\\
106 & \(e_1=7,\ e_2\ge7\) & \(\ge6\) & \(33\,079\) & 0\\
81 & \(e_1,e_2\ge5,\ \max(e_1,e_2)\ge6\) & \(\ge4\) & \(57\,575\) & 0\\
\hline
\end{tabular}
\end{center}
Here the lower bounds on the selected exponents are \(8,7,5\),
respectively. In forming each list we omit exponents having a
proper divisor at least eight. Replacing such an exponent by the
divisor preserves the conditions in the row.

For the first row we tabulate all target powers up to \(B_0\) of
exponent at least eleven. For the remaining exponents it suffices
to test \(4,5,6,7,9\), since eighth and tenth powers are fourth and
fifth powers. We first test membership in the sets of signed power
residues at the same exponent for several moduli, then take exact
integer roots. For the other two rows we tabulate all possible
target powers. Each lookup in the table is checked by integer
equality. To see the size of the integers involved, the two absolute
values of \(\overline X Y\) are at most \(uB_0\). In the subsequent
steps we only multiply by \(u\) while both coefficients are bounded
by \(B_0\). The update
\((a,b)\mapsto(a+2b,a+b)\) and the norm expression therefore fit
in signed \(128\)-bit integers even for \(B_0=2^{119}\).

By Proposition~\ref{prop:bounds}, the first row excludes two
exponents at least eight. The second excludes a seventh power
paired with an exponent at least seven when the third is at least
six. We shall use the last row after treating repeated fourth and
fifth powers.

\subsection{Two auxiliary fields}

For the next three factorizations we use the quadratic extensions
\[
       L_8=K(i)=\Q(\zeta_8),\qquad L_3=K(\zeta_3).
\]
Write \(\N_j=\N_{L_j/\Q}\) for \(j=8,3\). We choose \(\zeta_8\) with \(\zeta_8^2=i\) and
\(\zeta_8+\zeta_8^{-1}=\pi\).

\begin{lemma}\label{lem:first-fields}
Both \(L_8\) and \(L_3\) have class number one. Their unit groups
are generated by \(u\) and the roots of unity of orders \(8\)
and \(6\), respectively.
\end{lemma}

\begin{proof}
The discriminants are \(256\) and \(576\). For \(L_8\) we use the
power basis of \(\zeta_8\). For \(L_3\) the quadratic discriminants
\(8,-3\) are coprime, so that
\(1,\pi,\zeta_3,\pi\zeta_3\) form an integral basis.
Writing \(\pi_{\rm circ}\) for the circle constant, the Minkowski
bounds are \(24/\pi_{\rm circ}^2\) and \(36/\pi_{\rm circ}^2\).
In the first field the unique prime above \(2\) is generated by
\(1-\zeta_8\). In the second the primes above \(2\) and \(3\) have
norms \(4\) and \(9\), respectively. This proves the class number
assertion.

The quadratic subfields are generated by square roots of
\(-1,2,-2\) in \(L_8\) and of \(-3,2,-6\) in \(L_3\).
Comparing with the cyclotomic fields of degrees \(1,2,4\) gives
the asserted orders of the groups of roots of unity.
Let \(\epsilon\) be a unit and let conjugation now denote complex
conjugation. By Kronecker's theorem
\(\xi=\epsilon/\overline\epsilon\) is a root of unity. If
\(\xi=\eta^2\) for a root of unity \(\eta\) in the same field, then
\(\epsilon/\eta\) belongs to \(R^\times\). Otherwise, in \(L_8\)
the root \(\xi\) is a primitive eighth root. Then
\(\epsilon/(1+\xi)\) belongs to \(K\), but has order \(-1\)
at the prime over \(2\). Every element of \(K^\times\) has even
order there by ramification in \(L_8/K\). In \(L_3\) the same argument at the prime above \(3\)
uses \(1+\xi\) for a primitive sixth root, and \(\sqrt{-3}\)
in place of \(1+\xi\) when \(\xi=-1\).
\end{proof}

For \(j\in\{8,3\}\) and \(0\ne D\in\OO_{L_j}\), let
\(d_+,d_-\) denote its absolute values at the complex places above
the two real places of \(K\). Multiplying \(D\) by a power of \(u\)
puts \(d_+/d_-\) in \([u^{-1},u]\). We then have
\begin{equation}\label{eq:first-balance}
 \frac{d_+^2+d_-^2}{2}
   =\frac{\sqrt{\N_j D}}2
     \left(\frac{d_+}{d_-}+\frac{d_-}{d_+}\right)
   \le \sqrt{2\N_j D}.
\end{equation}
In recovering two coefficients of a linear form we may suppress
a common factor \(u^j\) whenever we test only absolute norms and
coprimality. If the coefficients must themselves be powers, we
shall account for this factor separately.

\subsection{Fourth powers and cubes}

\begin{lemma}\label{lem:first-pairs}
There is no solution with two fourth powers. There is also no
solution with two exponents in \(\{6,9\}\) and the third at least \(5\).
\end{lemma}

\begin{proof}
Denote the third exponent by \(r\). We first consider
\(X^4+Y^4=\pm Z^r\). Each odd element has fourth power congruent
to \(1\) modulo \(\pi^4\), as we see by writing it as \(1+\pi w\).
Thus two odd bases would give a sum of \(\pi\)-order \(2\).
Exactly one of \(X,Y\) is even. The four factors
\(X-\zeta_8^jY\) for odd \(j\) are consequently pairwise coprime
in \(\OO_{L_8}\). Indeed any common prime must divide the difference
of two distinct roots of \(T^4+1\) and hence lies above \(2\).

The relative norms of \(X\pm\zeta_8Y\) are \(X^2\pm\pi XY+Y^2\).
Their product is \(X^4+Y^4\). Changing the sign of \(Y\), we may
therefore suppose that
\[
      \N_8(X-\zeta_8Y)
        \le |\N(X^4+Y^4)|^{1/2}
        \le e^H<2^{69}.
\]
By Lemma~\ref{lem:first-fields}, this linear factor is a unit
times an \(r\)th power.

For \(X^4-Y^4=\pm Z^r\) we use \(X-iY\). Its order at
\(1-\zeta_8\) equals \(t=\ord_\pi(X^2+Y^2)\), by taking the
relative norm. If one base is even, then \(t=0\). Otherwise write
\(X/Y=a+b\pi\) with \(a,b\in\Z_2\) and \(a\) odd. In
\[
       (X/Y)^2+1=a^2+2b^2+1+2ab\pi
\]
the order is \(2\) for even \(b\) and \(3\) for odd \(b\).
Away from \(2\) the factors are again coprime. Moreover
\(X_\sigma^2+Y_\sigma^2\le2M_\sigma^{1/2}\), and hence
\(\N_8(X-iY)\le4e^H<2^{71}\).

It follows that, up to a common real unit, the two linear forms
are among the elements
\[
 \zeta_8^j(1-\zeta_8)^tD^r,\qquad 0\le j<4,\qquad D\in\OO_{L_8},
\]
where the ranges are
\[
 \begin{array}{@{}lll@{}}
    \text{sum} &t=0, &\N_8(D)^r\le2^{69},\\
    \text{difference} &t\in\{0,2,3\}, &2^t\N_8(D)^r\le2^{71}.
 \end{array}
\]
To enumerate \(D=a+b\zeta_8+c\zeta_8^2+d\zeta_8^3\), put
\[
 s=a^2+b^2+c^2+d^2,\qquad h=a(b-d)+c(b+d).
\]
Its relative norm is \(s+h\pi\), so \(\N_8 D=s^2-2h^2\).
For a norm bound \(\N_8 D\le M\), \eqref{eq:first-balance} gives
\(s\le\sqrt{2M}\). Multiplication by \(\zeta_8\) permutes the
coefficients cyclically up to sign. We may take \(a>0\) maximal in
absolute value. If the resulting linear form has coefficients
\(v,w,\ell,n\) in this basis, we recover
\[
\begin{array}{c|cc}
 & X & Y\\ \hline
 X-\zeta_8Y&v-\ell-n\pi&-w-n-\ell\pi\\
 X-iY&v+(w-n)\pi/2&-\ell-(w+n)\pi/2 .
\end{array}
\]
We retain integral pairs of coprime nonzero nonunits and require
\(|\N(X^4\pm Y^4)|\) to be an \(r\)th power greater than one.
For each \(r\) in \eqref{eq:first-exponents} up to \(137\),
\file{beal\_44\_sieve.py} gives no such pair.

Now take two exponents in \(\{6,9\}\). Absorbing signs into the
cubes, write \(A^3-B^3=\pm Z^r\). In \(L_3\) consider the factor
\[
        A-\zeta_3 B=(A-B)+(1-\zeta_3)B.
\]
If the prime over \(3\) divides it, \(B\) is a unit there and
\(A-B\in K\) has positive even order. Thus the factor has order
one. Away from \(3\) all its orders are multiples of \(r\).
At each real embedding,
\(A_\sigma^2+A_\sigma B_\sigma+B_\sigma^2\le3M_\sigma^{2/3}\).
It suffices to enumerate
\[
  \zeta_3^j(1-\zeta_3)^tD^r,\qquad
     0\le j<3,\quad t\in\{0,1\},\quad
     9^t\N_3(D)^r\le9e^{4H/3}<2^{95},
\]
where in the calculation we use the upper bound \(2^{95}\).
For \(D=a+b\pi+(c+d\pi)\zeta_3\), the left hand side of
\eqref{eq:first-balance} is
\(a^2-ac+c^2+2(b^2-bd+d^2)\). Rotation by a sixth root puts
\(a+c\zeta_3\) in the sector \(0\le c\le a\), or \(b+d\zeta_3\)
in \(0\le d\le b\) when \(a=c=0\). For each resulting form we
read off \(A,-B\) in the basis \(1,\zeta_3\).
Since \(A,B\) are signed squares or cubes, their absolute norms
must each be a square or a cube greater than one. Moreover
\((A,B)=R\) and
\(|\N(A^3-B^3)|\) must be an \(r\)th power greater than one.
The calculation in \file{beal\_69\_sieve.py} leaves no pair
for any \(5\le r\le137\).
\end{proof}

We have now excluded all triples with
\(\min(p,q,r)\ge6\). Indeed, after excluding two exponents at
least eight and two equal to six, we are left with a seventh power
and another power of exponent at least seven. The second row of the
calculation with pairs applies.

\subsection{A fourth power and a sixth power}

\begin{lemma}\label{lem:first-46}
Two of the exponents cannot be \(4\) and \(6\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:first-pairs} we may take the third exponent
\(r\) in \eqref{eq:first-exponents} with \(r\ge5\). Write
\(A=x^2\) and \(B=y^3\), so that \(A^2\pm B^2=\pm Z^r\).

For the sum, \(A,B\) cannot both be odd by the order calculation
for \(X^2+Y^2\) above. Hence \(A+iB\) and \(A-iB\) are coprime in
\(\OO_{L_8}\). We have
\[
     A-iB=u^k\zeta_8^jD^r,\qquad
     1<\N_8(D)^r=|\N Z|^r\le e^{2H}<2^{138}
\]
with \(\N_8 D\) odd. The least odd prime ideal norm in \(L_8\) is
\(9\), since the residue degree of an odd prime is its order
modulo \(8\). Thus \(r\le43\). We use the enumeration of
Lemma~\ref{lem:first-pairs}, imposing \(2|h|\le s\) on \(D\)
by \eqref{eq:first-balance}. It suffices to use \(j=0,1\),
since multiplying by \(i\) interchanges the entries up to sign
and we try both assignments of square and cube.

For the difference put \(L=A-B\), \(J=A+B\).
A common prime divides \(2A\) and \(2B\), hence lies over \(2\).
If \(A,B\) are odd, both factors are even and their smaller
\(\pi\)-order is at most two since \(L+J=2A\). If the smaller
order is one, both are one, contradicting \(r\mid\ord_\pi(LJ)\).
Consequently one order is two and the other is congruent to
\(r-2\) modulo \(r\). If just one of \(A,B\) is even, both
factors are odd. Thus up to interchange we have
\[
 \begin{split}
    L&=\eta_1\pi^{t_1}D_1^r,\qquad
    J=\eta_2\pi^{t_2}D_2^r,\qquad \eta_1,\eta_2\in R^\times,\\
    (t_1,t_2)&\in\{(0,0),(2,r-2)\}.
 \end{split}
\]
In both cases \(D_1\) is odd, and \(D_2\) is odd if \(t_2=0\).
We impose
\[
   2^{t_i}|\N D_i|^r\le4e^H<2^{71},\qquad
   2^{t_1+t_2}|\N(D_1D_2)|^r\le e^{2H}<2^{138}.
\]
These follow from \(|L_\sigma|,|J_\sigma|\le2M_\sigma^{1/2}\)
and \(LJ=\pm Z^r\). In the even case we get \(2^{r-2}<2^{71}\),
so \(r\le72\). If both factors are odd, \(|\N Z|\ge7\) since \(3\) and
\(5\) are inert. Thus \(r\le49\), since \(7^{50}>2^{138}\).

Put \(P_\sigma=\max(|A_\sigma|,|B_\sigma|)\). Since
\(P_+P_-\le e^H\), multiplying \(A,B\) by a common unit to put
\(P_+/P_-\) in \([1/u,u)\) gives
\[
        |L_\sigma|,\ |J_\sigma|
                \le2\sqrt u\,e^{H/2}<8\cdot10^{10}.
\]
For each \(t_i\) we enumerate \(D_i\) up to associates and retain
all unit multiples of \(\pi^{t_i}D_i^r\) in this range, up to sign.
For example, reducing this last element by \eqref{eq:first-cone}
first, it suffices to take powers \(u^k\) with \(|k|\le30\), since
\(u^{29}>8\cdot10^{10}\). We pair factors congruent modulo \(2R\)
and take their half-sum and half-difference. Changing either sign
only exchanges or negates the two entries.

The computation in \file{beal\_46\_certificate.cpp} tests the
two absolute norms for a square and a cube, both greater than one.
For the sum these tests leave ten pairs, none primitive. The
count includes rotations arising from ties for the largest absolute
coefficient of \(D\).
For the difference, exactly \(53\) primitive pairs remain for each
of the \(20\) values of \(r\) considered. We can identify them all.
Since \(u^{28}<8\cdot10^{10}<u^{29}\), the pairs of factors
\[
                   u^j,\ u^{j+4},\qquad -28\le j\le24,
\]
occur in every list for \((t_1,t_2)=(0,0)\). Their half-sums and
half-differences are, up to signs,
\(3u^{j+2}\) and \(2\pi u^{j+2}\). These are coprime, with
absolute norms \(9\) and \(8\), so they account for all \(53\)
pairs. The first has order one at the inert prime \(3\). No
unit multiple of it can be either a square or a cube.
We also test both assignments directly, allowing
signs and a common factor \(u^j\), \(0\le j<6\), as in
\file{beal\_46\_certificate.py}. A sixth power of a unit preserves
both conditions.
\end{proof}

\begin{remark}
For the sum, \eqref{eq:first-balance} gives
\(d_\pm^2\le u\sqrt{\N_8 D}\). Each coefficient of \(D^j\) in the
power basis is a Fourier average of the four conjugates, so for
\(j\le r\) it has absolute value at most \(u^{43/2}2^{138/4}<2^{62}\).
Thus we can store the coefficients in signed \(64\)-bit integers
and multiply in \(128\) bits. For the difference the program balances
the two absolute values of \(D_i\) to within a factor \(u\) before
taking powers. Hence each absolute value of \(\pi^{t_i}D_i^r\) is
at most \(u^{71/2}2^{71/2}<2^{81}\) for the exponents tested.
\end{remark}

\subsection{Two fifth powers}

\begin{lemma}\label{lem:first-fifth}
Two of the exponents cannot both be \(5\).
\end{lemma}

\begin{proof}
Absorbing signs into the bases, write \(X^5+Y^5=\pm Z^r\) and put
\[
 \begin{split}
    D&=X+Y,\\
    F&=X^4-X^3Y+X^2Y^2-XY^3+Y^4
       =D^4-5D^2XY+5(XY)^2 .
 \end{split}
\]
Thus \(DF=\pm Z^r\). The congruences
\(F\equiv5X^4\bmod D\) and \(F\equiv D^4\bmod5\) show that a common
prime of the two factors must lie over \(5\). Since \(5\) is inert,
we put \(c=5\) if \(5\mid D\), and \(c=1\) otherwise. In the former
case \(5\nmid XY\), and the displayed expression for \(F\) gives
\(\ord_5(F)=1\). As \(R\) is principal, we obtain
\begin{equation}\label{eq:first-factors}
      D=c^{r-1}\eta d^r,\qquad F=c\theta V^r,
      \qquad \eta,\theta\in R^\times .
\end{equation}

For \(P_\sigma=\max(|X_\sigma|,|Y_\sigma|)\) we have
\[
           \tfrac12 P_\sigma^4\le F_\sigma\le 5P_\sigma^4.
\]
Indeed \(F_\sigma/P_\sigma^4=(1+t^5)/(1+t)\) for some
\(t\in[-1,1]\), with the limiting value at \(-1\).
For \(t\ge0\) the quotient lies in \([1/2,1]\), and for
\(t\le0\) it is the sum of the first five powers of \(-t\)
starting at exponent zero. In particular
\(\N F\ge|\N X|^4/4>1\).
At a prime of \(F\) away from \(5\), the residue of \(-X/Y\)
has order exactly five. Thus the prime ideal norm is \(1\) modulo
\(5\). The smallest such norm in \(R\) is \(31\), since an odd
rational prime splits precisely when it is \(\pm1\) modulo \(8\).

Multiplication of \(X,Y\) by a common unit preserves
\eqref{eq:first-factors}. We may therefore assume \(D_+>0\) and
\(1\le P_+/P_-<u^2\). Since
\(P_+P_-\le e^{2H/5}<194122508=B_5\), we obtain
\begin{equation}\label{eq:first-fifth-box}
 P_+<33637,\qquad P_-<13933,\qquad
 |\N D|<4B_5,\qquad \N F<25B_5^4 .
\end{equation}
If \(c=1\), then \(31^r\le\N F<31^{24}\), hence \(r\le23\).
If \(c=5\), then \(5^{2(r-1)}\le|\N D|<5^{14}\), hence \(r\le7\).

\smallskip\noindent\textbf{The case \(r\ge5\).}
The reduced exponents \(r\ge5\) are \(5,6,7,9,11,13,17,19,23\). For each
applicable \(c\) we enumerate reduced \(d,V\) with
\[
      c^{2(r-1)}|\N d|^r<4B_5,\qquad
      c^2|\N V|^r<25B_5^4 .
\]
Every prime ideal divisor of \(V\) has norm congruent to \(1\)
modulo \(5\). In testing the possible norms of \(V\), an inert
rational prime must occur with even multiplicity.
We retain the unit multiples in \eqref{eq:first-factors}
satisfying \(D_+>0\), \(|D_\sigma|\le2P_\sigma\) and
\(0<F_\sigma\le5P_\sigma^4\), using the bounds for \(P_\sigma\)
in \eqref{eq:first-fifth-box}. In either direction we stop as
soon as the increasing absolute value exceeds its bound.

We recover \(X,Y\) from the identities
\[
    5(X^2+Y^2)^2=D^4+4F,\qquad
    (X-Y)^2=2(X^2+Y^2)-D^2 .
\]
We take the totally positive root in the first step. In the second
step the two signs interchange \(X,Y\). For the square test, if
\(a+b\pi=(s+t\pi)^2\), then \(2s^2=a\pm\sqrt{a^2-2b^2}\).
We try both signs and check the resulting square by multiplication
in \(R\). We also require that \(D\) and the second root be
congruent modulo \(2R\), so that \(X,Y\) are integral. The program \file{fifth\_higher.cpp} gives no pair of
nonzero nonunits. For \(c=1\) the numbers of pairs \((D,F)\)
passing the square and integrality tests are \(38\) for \(r=5\)
and \(24\) for each other \(r\). For \(c=5\) there are none.

\smallskip\noindent\textbf{The case \(r=4\).}
Here enumeration of \(V\) would be costly. Instead we first
eliminate the unit in \(F\). By total positivity, after changing
\(V\) by a unit, we have \(F=cV^4\) or \(F=cu^2V^4\).
In \(R/3R=\F_9\) the nonzero fourth powers are \(\pm1\), and
\(u^2=-\pi\). If \(D=0\) in this field, then \(F=5X^4\ne0\).
Otherwise, putting \(w=X/D\), we obtain
\[
  F/D^4=1-5w(1-w)+5w^2(1-w)^2
        \in\{1,2,2+\pi,2-\pi\}
\]
by substituting the nine elements of \(\F_9\).
In neither case can \(F\) be \(0\) or \(\pm\pi\) modulo \(3\).
Hence \(F=cV^4\).

If \(c=1\) and \(\pi\mid D\), then \(4\mid D\) by
\eqref{eq:first-factors}. Substitution of \(Y=D-X\) gives
\(F\equiv5X^4\bmod8\). The rational coefficient of the fourth
power of an odd element \(a+b\pi\) is
\(a^4+12a^2b^2+4b^4\equiv1\bmod8\). Since \(X,V\) are odd, this
is a contradiction. Also, if \(c=1\), reduction at any odd prime
ideal of \(D\) shows that \(5\) must be a fourth power in its
residue field.

We now enumerate \(D=c^3\eta d^4\) using these conditions.
Starting from the reduced associate of \(c^3d^4\), it suffices
to try \(u^k\) with \(|k|\le18\), since its first embedding is at
least one and its second has absolute value greater than \(1/u\).
There are \(82\) choices for \(D\) if \(c=1\), and \(50\) if
\(c=5\). For each we write \(X=a+b\pi\), \(Y=D-X\), taking
\(X_+\ge Y_+\) by symmetry. We have
\[
           2\sqrt2\,|b|=|X_+-X_-|<33637+13933,
\]
so we may use \(|b|\le16820\). For fixed \(b\), the bounds on
the two embeddings of \(X,Y\) and the ordering at the first
embedding give an interval for \(a\).
For a rational prime \(\ell\), we require
\[
       D^4-5D^2XY+5(XY)^2\in
             \{cv^4\mid v\in R/\ell R\}\pmod{\ell R}.
\]
We form the set on the right by running through both coefficients
of \(v\) modulo \(\ell\). For fixed \(b\) we combine the admissible
classes of \(a\) for \(\ell=3,7,17,41\) by the Chinese remainder
theorem. The program \file{fifth\_quartic.cpp} then applies the
same test at
\[
    11,13,19,23,31,47,73,79,89,97,103,113,127,137.
\]
Of the \(74\) remaining pairs, none has both entries nonzero
and nonunits.
\end{proof}

\subsection{Two seventh powers}

\begin{lemma}\label{lem:first-seventh}
Two of the exponents cannot both be \(7\).
\end{lemma}

\begin{proof}
It remains to consider \(X^7+Y^7=\pm Z^r\) for \(r=4,5\).
Put \(D=X+Y\), \(Q=XY\) and
\[
        F=\frac{X^7+Y^7}{D}
          =D^6-7D^4Q+14D^2Q^2-7Q^3.
\]
The primes over \(7\) are generated by \(3+\pi\) and \(3-\pi\).
Let \(c\) be the product of those generators which divide \(D\),
with \(c=1\) if neither does. At each prime of \(c\) we have
\(Q\) a unit locally, and the formula gives order one for \(F\).
The other primes above \(7\) do not divide \(F\). Away from \(7\)
the factors \(D,F\) are coprime. Moreover \(F\) is totally positive
by strict monotonicity of the seventh power at each real place.
Consequently
\[
    D=c^{r-1}\eta d^r,\qquad
    \N F=(\N c)n^r,\qquad \eta\in R^\times,\quad n\in\Z_{>0}.
\]
We again take \(D_+>0\), \(1\le P_+/P_-<u^2\), where
\(P_\sigma=\max(|X_\sigma|,|Y_\sigma|)\).
This time \(P_+P_-\le e^{2H/7}\), giving
\[
   P_+<2202,\qquad P_-<913,\qquad
   |\N D|\le4e^{2H/7}<3327471 .
\]

For each \(c\) we enumerate reduced \(d\) with
\((\N c)^{r-1}|\N d|^r<3327471\), omitting those divisible by
a prime above \(7\) outside \(c\). As for fifth powers, \(|k|\le16\)
suffices for the powers of \(u\) multiplying the reduced associate
of \(c^{r-1}d^r\). There are \(174\) choices of \(D\) for \(r=4\)
and \(92\) for \(r=5\). Writing \(X=a+b\pi\), \(Y=D-X\), we take
\(|b|\le1102\) and \(X_+\ge Y_+\). At each of the first \(29\)
primes \(\ell\ne7\) with \(\ell\equiv1\bmod r\), we require
\(\N F\equiv(\N c)t^r\bmod\ell\) for some \(t\in\F_\ell\).
The program \file{seventh.cpp} leaves \(204\) pairs. Of these,
\(52\) have both entries nonzero and nonunits, and all \(52\)
have a common prime divisor.
\end{proof}

\begin{remark}
In the calculations for fifth and seventh powers we round the
embedding bounds outwards using
\[
        1414213562373095<10^{15}\sqrt2<1414213562373096.
\]
For \(0\le x<122\) the tail of the exponential series after degree
\(120\) is at most \(x^{121}/(121!(1-x/122))\). The program
\file{bounds.py} uses the analogous estimate with \(360\) terms.
In the square tests for fifth powers the two absolute values of
\((D^4+4F)/5\), even after rounding, are less than
\(36\cdot33638^4/5<2^{63}\). Hence the two terms in the norm fit
in signed \(128\) bits, and its square root, when integral, fits
in signed \(64\) bits. For reduced \(V\), the absolute values of
\(cV^r\) before reduction are at most
\(5B_5^2u^{23}<2^{87}\).
\end{remark}

\subsection{Restrictions on the remaining exponents}

We use the small-height calculation to bound the exponent of the
even base. For each odd base we use the fact that its absolute
norm is at least seven.

\begin{proposition}\label{prop:remaining}
In a primitive solution we have
\[
         \frac{81}{2}\log2<H<47.71,\qquad m<12,
\]
where \(m\) is the valuation of the even term with \(v(2)=1\).
The exponent of the even base is at most \(23\), and all three
exponents are at most \(44\). Put
\[
      \mathcal P=\{11,13,17,19,23,29,31,37,41,43\}.
\]
After reduction to \eqref{eq:first-exponents} and permutation,
the signature \((h,f,r)\) belongs to the following list of \(45\)
possibilities.
\[
\begin{array}{@{}ccr@{}}\hline
 (h,f)&r&\text{Number}\\ \hline
 (4,5)&\{7,9\}\cup\mathcal P &12\\
 (4,7)&\{9\}\cup\mathcal P   &11\\
 (5,6)&\{7\}\cup\mathcal P   &11\\
 (5,7)&\{9\}\cup\mathcal P   &11\\ \hline
\end{array}
\]
\end{proposition}

\begin{proof}
The upper bound follows from Proposition~\ref{prop:bounds}.
If \(e^{2H}\le2^{81}\), we may use the last row of the calculation
with pairs. Indeed, by Lemmas~\ref{lem:first-pairs} and
\ref{lem:first-fifth} we have at most one fourth power and at
most one fifth power after reduction. Thus two exponents are at
least five and one of these is at least six. This proves the
strict lower bound.

Suppose \(m\ge12\). Take \(g=g_4\) and choose the measured term
\(A\) by Lemma~\ref{lem:common}. If \(A\) is odd, the loss above
\(2\) is at most \(1/6\) by Lemma~\ref{lem:dyadicodd}.
If \(A\) is even, \eqref{eq:restart} gives
\[
           \lambda_v\le4g-\tfrac14-(m-4)(T_X-g)<\tfrac16 .
\]
With \(D=1/6\), \eqref{eq:heightcap} now gives
\(H<27.81<(81/2)\log2\), a contradiction. Since the valuation
of the even base is at least \(1/2\), its exponent is at most
\(23\).

Finally suppose an odd base has exponent at least \(45\). We
measure its power \(A\), irrespective of its size at either real
embedding. Put
\[
                    g'=\frac{4g_4+41T_X}{45}.
\]
At every odd prime where \(v(A)=n>0\) we have \(n\ge45\), and
\[
      4g_4+(n-4)T_X-ng'=(n-45)(T_X-g')\ge0.
\]
Thus Lemma~\ref{lem:oddloss} gives the same losses at rate \(g'\),
including \(5/36\) at \(3\). At the prime above \(2\), \(A\) is
a unit and the loss remains at most \(41/48\). Since an odd
nonunit has absolute norm at least \(7\), \eqref{eq:localterm}
gives the contradiction
\[
 \begin{aligned}
  5.05559
    &< (4g_4+41T_X)\frac{\log7}{2}\le g'L_A\\
    &< \frac{47.71}{12}+C_0+\frac{41}{48}\log2<5.04423 .
 \end{aligned}
\]
These bounds apply before any reduction of the exponents.

Now reduce and order the exponents so that \(h\le f\le r\).
The exclusion of triples with all exponents at least six gives
\(h=4\) or \(5\), and that of two exponents at least eight gives
\(f\le7\). We have excluded repeated \(4,5,7\) and the pair
\(4,6\) in any positions. The cubic factorization in
Lemma~\ref{lem:first-pairs} excludes \((5,6,6)\) and \((5,6,9)\).
This gives precisely the four rows of the table, which we treat
in Section~\ref{sec:mixed}.
\end{proof}
\section{The remaining signatures}\label{sec:mixed}

\subsection{Bounds for the individual terms}

Write \((h,f,r)\) for a signature in Proposition~\ref{prop:remaining}, with
bases \(x,y,z\) in that order. We shall enumerate \(y\) and \(z\) up to units
and ask whether a signed sum of their powers can be an \(h\)th power up
to a unit. For this purpose we need good bounds on the norms of the two
powers separately. We write \(L_j\) for \(L_T\) when \(T\) is the term of
exponent \(j\). For brevity put
\[
 F(H,g,D)=\frac{H/12+C_0+D\log 2}{g},\qquad
 G(g,D)=\frac{C_0+(D+g)\log 2}{g-1/12}.
\]
By \eqref{eq:localterm} we have \(L_T<F(H,g,D)\) for \emph{any}
measured term \(T\) with rate \(g\) and dyadic loss at most \(D\).
For the term furnished by Lemma~\ref{lem:common} we also have
\(H<G(g,D)\) by \eqref{eq:heightcap}.
The numerical comparisons below are made with rational bounds for
logarithms and exponentials in \file{bounds.py} of \cite{Data}.

\begin{lemma}\label{lem:mixed-bounds}
For the signatures \((4,7,r)\) we have \(H<44.10\). For \((5,f,r)\) we have
\[
 H<42.06,\qquad L_f,L_r<40.74.
\]
For \((5,6,7)\) we have the stronger bounds \(H<39.6\) and \(L_6,L_7<38.91\).

For \((4,5,r)\) we may use the following upper bounds. The columns
\(D_4,D_5,D_r\) refer to the dyadic losses at rates \(g_4,g_5,g_7\),
respectively. The last three bounds are strict.
\[
\begin{array}{@{}ccccrrr@{}}\hline
 \text{Even base}&D_4&D_5&D_r&H&L_5&L_r\\ \hline
 x&2g_4+1/4&2/3&2/3&37.282&36.59&35.8\\
 y&41/48&5g_5/2+1/3&41/48&44.7&41.824&42.3\\
 z&35/48&35/48&3g_7+1/3&41.5&40.16&39.3\\ \hline
\end{array}
\]
\end{lemma}

\begin{proof}
Let \(m\) be the valuation of the even term, with \(v(2)=1\), and let \(T\)
be as in Lemma~\ref{lem:common}. For \((4,7,r)\), suppose first that \(T\)
is the fourth power. If it is even, then \(m=2\) or \(m\ge4\), giving
loss at most \(2g_4+1/4\) or \(4g_4\), respectively, by the small-order
estimate and \eqref{eq:restart}. If it is odd, then \(m\ge7/2\), so the
loss is at most \(35/48\). Thus \(G(g_4,35/48)\) suffices in either case.
For either other choice of \(T\) we can use \(G(g_6,41/48)\). Both
bounds are less than \(44.10\).

When \(h=5\), we have \(H<G(g_5,41/48)<42.06\). Measuring each of the
higher powers in turn gives
\(L_f,L_r<F(42.06,g_6,41/48)<40.74\).
For \((5,6,7)\), if \(T\) is the fifth power and is odd, then \(m\ge3\).
If it is even, then \(m=5/2\) or \(m\ge5\), giving loss at most
\(\max\{5g_5/2+1/3,4g_5\}<35/48\). Consequently
\[
 H<\max\{G(g_5,35/48),G(g_6,41/48)\}<39.6 .
\]
Using \(F(39.6,g_6,41/48)\) gives the asserted bounds on \(L_6,L_7\).

Now let \((h,f)=(4,5)\). In the first row of the table \(m\) is a positive
even integer. Thus an odd measured term has loss at most \(2/3\).
In the second row \(m=5/2\) or \(m\ge5\), and in the third \(m\ge7/2\).
Lemmas~\ref{lem:dyadicodd}--\ref{lem:dyadiclarge}, including \eqref{eq:restart}, give the three
loss columns. In the first row the maximum of
\(G(g_4,D_4),G(g_5,D_5),G(g_7,D_r)\) is less than \(37.282\).
Equation~\eqref{eq:localterm} then gives the last two entries.

In the other two rows we can exploit the relation between the real
places. Suppose that \(H\) is at least the proposed bound \(H_0\) in
the row under consideration. Put
\[
 s=\exp(L_5-H),\qquad t=\exp(L_r-H).
\]
Since \(g>1/12\), the difference \(F(H,g,D)-H\) decreases with \(H\).
Evaluating at \(H_0\) gives, componentwise,
\[
 (s,t)<\begin{cases}
 (0.057,0.090)&\text{if }H_0=44.7,\\
 (0.262,0.069)&\text{if }H_0=41.5.
 \end{cases}
\]
At a real place \(\sigma\) divide all three absolute values by
\(M_\sigma\). The largest resulting value is \(1\) and the other two
sum to \(1\). The two values for \(y^5\) have product \(s^2\), so one is
at most \(s\). Likewise one value for \(z^r\) is at most \(t\). These
places must be distinct since \(s+t<1\). Where \(y^5\) is small the
other two values are at least \(1-s\), and similarly for \(z^r\).
Using the products again, we may therefore replace the two small
upper bounds by
\[
 s'=\frac{s^2}{1-t},\qquad t'=\frac{t^2}{1-s}.
\]
It follows that \(L_4\ge H+\tfrac12\log((1-s')(1-t'))\). Combining
this with \eqref{eq:localterm} yields
\[
 H<\frac{C_0+D_4\log2-(g_4/2)\log((1-s')(1-t'))}{g_4-1/12}.
\]
The right hand side increases in both \(s\) and \(t\) in the indicated
ranges. The respective bounds are \(44.63\) and \(41.18\), contradicting
\(H\ge H_0\) in each case. Substitution of \(H_0\) in
\eqref{eq:localterm} now gives the remaining norm bounds.
\end{proof}

\subsection{The relative unit and the local tests}

We describe two enumerations of all the signatures in
Proposition~\ref{prop:remaining}. Both use Lemma~\ref{lem:mixed-bounds}.
The programs and the complete lists of parameters and results are
given in \cite{Data}.

Let \(X,Y\) be associates of the two powers of exponents \(f,r\).
Dividing the signed relation by a common unit, we see that
\[
 W=X\pm u^kY\in R^\times R^h,\qquad k\in\Z,
\]
where \(R^\times R^h\) denotes the set of unit multiples of \(h\)th
powers in \(R\). The signs include all placements of the three terms
in the original equation. The absolute norm of a unit is one, so
the products of magnitudes at opposite real places satisfy
\begin{equation}\label{eq:opposite-products}
 |X_-Y_+|u^k\le e^{2H},\qquad |X_+Y_-|u^{-k}\le e^{2H}.
\end{equation}
These inequalities bound \(k\) in both directions.

For some single \(j\in\{0,\ldots,h-1\}\) we must have
\begin{equation}\label{eq:mixed-residue}
 W\bmod dR\in\{\pm u^j v^h:v\in R/dR\}
\end{equation}
for every modulus \(d\) we use. We may allow the sign to vary with
\(d\). At a split odd prime we substitute both roots of \(2\) in the
residue field for \(\pi\). We always include zero among the powers.
For a fixed residue of one summand we store the indices of the
other summand satisfying a local condition as a set of bits. Taking
the intersection implements simultaneous conditions. In a list
ordered by an archimedean bound we retain the entire permissible
initial segment, including the relevant bits of its last word.

\subsection{The fourth powers}

Here \(h=4\). At primes \(p\equiv1\pmod8\) the sign in
\eqref{eq:mixed-residue} is immaterial, since \(-1\) is a fourth power.
At \(41\) and \(313\) both images of \(u\) are also fourth powers, as one
checks by raising them to \((p-1)/4\).

\subsubsection{The pair \texorpdfstring{\((7,r)\)}{(7,r)}}
We take \(X,Y\) to be the reduced associates of the two powers as in
\eqref{eq:first-cone}. The program \file{beal\_47\_sieve.cpp}
tests \(\pm X+u^kY\). We bound each absolute norm and both products
in \eqref{eq:opposite-products} by
\(5\cdot2^{125}>e^{88.2}\). For \(k\ge0\) we order the second list by
a lower bound for \(|Y_+|\) and use the first product. For \(k<0\) we
use \(|Y_-|\) and the second product. Integer lower bounds for the
absolute values follow from
$
 1414213562<10^9\sqrt2<1414213563.$
If \(u^n=A+B\pi\) and \(n>0\), then
\(\lfloor u^n\rfloor=2A-\mathbf{1}_{2\mid n}\), since the conjugate
is \((-1)^nu^{-n}\). Using these lower bounds and integer division,
we check that even the smallest product in the relevant direction
exceeds the cutoff for \(k=99\) and for \(k=-99\). It continues to
increase in that direction. The cutoff is stored as an unsigned
\(128\)-bit integer and \(u^{99}<2^{126}\).

We intersect the conditions at \(41\) and \(313\) and then test for a
common \(j\) in both components at eighteen further split primes.
All \(92\) pairs left by these tests have a nonunit common divisor,
as verified by Euclidean division in \file{beal\_47\_verify.py}.

\subsubsection{The pair \texorpdfstring{\((5,r)\)}{(5,r)}}
This time we take the reduced bases \(y,z\), leave \(Y=y^5\) unchanged
and reduce \(z^r\) to \(Z\). We test \(Y\pm u^kZ\). We give the parameters
and counts for \file{beal\_45\_sieve.cpp}. Here \(b\) is
chosen so that \(e^{2H}<2^b\), and \(M\) and \(J\) are upper bounds for
\(|\N y|\) and \(100L_r\), respectively. The mode specifies which base is
even.
\[
\begin{array}{@{}crrrrrr@{}}\hline
 \text{Even base}&\text{Mode}&b&M&J&\text{Residue records}&
 \text{Coprime}\\ \hline
 x&4&108&2\,300\,000&3580&16&0\\
 y&5&129&18\,500\,000&4230&10&0\\
 z&7&120&11\,000\,000&3930&0&0\\ \hline
\end{array}
\]
Indeed \(|\N y|=\exp(2L_5/5)\), and we bound \(|\N Z|\) by
\(2^{\lceil 2J/(100\cdot0.693147)\rceil}\) using \(\log 2>0.693147\).
The largest of the three exponents in this last bound is \(123\).
For the reduced \(Z=A+B\pi\), both \(A^2\) and \(2B^2\) are at most
\(u^2|\N Z|\), so the norm fits in signed \(128\)-bit arithmetic.
The value \(129\) enters only a logarithmic comparison. We need
\(u^kZ\) only modulo the moduli of the sieve.

To see how the range of \(k\) changes with the choice of \(Y\), put
\(d=\max\{0,k-5,-k-1\}\). In units of \(\sqrt{|\N Y|}\) the first
embedding of \(Y\) lies in \([1,u^5)\), whereas for \(Z\) the corresponding
interval is \([1,u)\). Thus the larger product in
\eqref{eq:opposite-products}, with \(Y,Z\) in place of \(X,Y\), is at
least \(\sqrt{|\N Y\,\N Z|}\,u^d\). For \(d=0\) use the geometric mean.
Since \(2\log_2 u>2.54\), we obtain
\[
 5\log_2|\N y|\le 2b-\lfloor\log_2|\N Z|\rfloor-2.54d .
\]
We divide the right hand side by five and round up before taking
the corresponding power of two. In either direction the resulting
bound is nonincreasing and eventually falls below the minimum
possible norm, namely \(2\) for an even base and \(7\) for an odd one.

We group the first list by the residues of \(Y\) modulo \(41\) and \(17\).
For each \(j\) allowed at \(17\) we impose \eqref{eq:mixed-residue}
modulo \(16,3,5\) and at twenty more split primes with that same \(j\).
We also discard pairs that vanish at a common prime ideal.
Indeed, at a split odd prime two nonzero residues of norm zero
lie in the same kernel of projection precisely when their coefficient
vectors are proportional. A zero residue lies in both kernels.
At an inert prime only the zero residue has norm zero.
Euclidean division in \file{beal\_45\_verify.py} excludes all \(26\)
remaining records. This finishes the two families with \(h=4\).

\subsection{The fifth powers}

Let \(h=5\) and \(f\in\{6,7\}\). In \file{fifth\_mixed.cpp} we take reduced
bases \(a,b\) of exponents \(f,r\). For \((5,6,7)\) we use \(|\N a|\le430000\),
\(|\N b|\le68000\) and \(T=\lceil\exp(79.2)\rceil\). In all other cases
we use
$
 |\N a|^f,\ |\N b|^r\le\lceil\exp(81.48)\rceil,\ 
 T=\lceil\exp(84.12)\rceil .
$
In either case \(e^{2H}<T\) by Lemma~\ref{lem:mixed-bounds}.

Write \(a^f=u^{s_X}X\) and \(b^r=u^{s_Y}Y\) with \(X,Y\) reduced.
Changing the bases by units adds multiples of \(f,r\) to the two
unit exponents. Consequently we need only test
\[
 X\pm u^\ell Y,\qquad \ell\equiv s_Y-s_X\pmod{\gcd(f,r)} .
\]
For \(t=|\ell|>0\), write \(u^{t-1}=A+B\pi\). The reduction inequalities
and \eqref{eq:opposite-products} give
\begin{equation}\label{eq:mixed-shift}
 (A+B)\lfloor\sqrt{|\N X|}\rfloor\lfloor\sqrt{|\N Y|}\rfloor
 \le u^{t-1}\sqrt{|\N X\,\N Y|}\le T.
\end{equation}
We use the leftmost expression to bound the initial segment of
each list ordered by \(\lfloor\sqrt{|\N X|}\rfloor\). Both square-root
floors are checked by integer squaring. For every \(Y\) the inequality
already fails at \(t=95\) with the smallest first entry. Since \(A+B\)
increases with \(t\), this covers both tails.

For the residue tests we multiply the candidate by \(u^{s_X}\), obtaining
\(a^f\pm u^kY\) with \(k=\ell+s_X\). Thus \(k\equiv s_Y\pmod{\gcd(f,r)}\).
Since \(0\le s_X<f\), a range \(|\ell|\le q\) is covered by
\(-q\le k\le q+f\). We recover \(\ell\) separately in each group of
fixed \(s_X\) before applying \eqref{eq:mixed-shift}. We omit pairs
of even bases. We require the same \(j\) modulo five in both components
at \(31,41,71\). A change of sign preserves fifth powers. At \(601,751,1031\)
we check that both images of \(u\) are fifth powers and test membership
in the fifth powers directly.

Finally write \(a_\ell+b_\ell\pi=\overline X u^\ell Y\).
Both coefficients have absolute value at most \(T\) for a solution,
by \eqref{eq:opposite-products}. The absolute norm
$
 \big|\N X+(-1)^\ell \N Y\pm2a_\ell\big|$
must be a fifth power greater than one and at most \(T\). Here it is
essential to use \(\ell\) in the norm, since \(X\) has been reduced.
The residue tests leave \(13\,673\) records for \(f=6\) and \(755\) for
\(f=7\). None passes both the norm and coprimality tests.

For completeness, the products used to compute \(a_\ell,b_\ell\)
fit in signed \(128\)-bit integers even for candidates admitted by
the rounded bound. For \(t>0\) the two square-root floors in
\eqref{eq:mixed-shift} are at least \(8\) and \(11\). The sum of
absolute products in either coefficient is bounded by
\(X_+u^tY_+\), since taking absolute values of the coefficients of
\(u^{-t}\) gives those of \(u^t\). Using \(u^{t-1}\le\sqrt2(A+B)\) gives
\[
 X_+u^tY_+
 \le u^{t+2}\sqrt{|\N X\,\N Y|}
 \le u^3\sqrt2\,\frac98\,\frac{12}{11}T
 <25T<2^{127}.
\]
At \(t=0\) the individual norm bounds suffice.

\subsection{A second enumeration}

We give an independent finite verification in
\file{independent.cpp} and \file{independent.py} of \cite{Data}.
We retain the analytic bounds but change the choice of representatives,
the range of unit exponents and the local tests. This computation
uses no lists from the first search.

\subsubsection{Representatives and their number}
For \(a=A+B\pi\) put \(n_a=|\N a|\). Choose the sign so that \(A>0\)
or \(A=0\) and \(B>0\). We require
\begin{equation}\label{eq:mixed-cone}
 (A^2+2B^2)^2\le2n_a^2 .
\end{equation}
Indeed, with \(v=|a_+/a_-|\) we have
\((A^2+2B^2)/n_a=(v+v^{-1})/2\). Thus \eqref{eq:mixed-cone} means
\(u^{-1}\le v\le u\). Equality at an endpoint would give
\(A^2+2B^2=\sqrt2\,n_a\), impossible. Multiplication by \(u\) scales
\(v\) by \(u^2\), so we obtain exactly one representative of each
nonzero associate class. For \(n_a\le M\) we need only enumerate
\(A^2+2B^2\le2M\), including both signs of \(B\) when \(A>0\).
We do the same for \(b\).

If \(L_f<L\), we take the integer \(f\)th root of an upper bound for
\(\exp(2L)\) as the bound on \(n_a\). We use the analogous bound for
\(n_b\), taking \(L_j\le H\) when needed. For each exponential \(\exp(x)\)
we put \(w=x/128<1\) and use the integer ceiling of
\[
 \left(\sum_{i=0}^{48}\frac{w^i}{i!}
               +2\frac{w^{49}}{49!}\right)^{128}.
\]
This is an upper bound by the ratio of consecutive terms, and uses
only rational arithmetic.

For an independent count of the lists put
\[
 I(M)=\sum_{d=1}^M\chi_8(d)\lfloor M/d\rfloor,\qquad
 (\chi_8(0),\ldots,\chi_8(7))=(0,1,0,-1,0,-1,0,1),
\]
where \(\chi_8\) is periodic modulo eight. The number of integral ideals
of norm \(p^j\) is \(j+1\) at a split prime, one for even \(j\) and zero
for odd \(j\) at an inert prime, and one at \(2\). These are the
coefficients of the convolution of the constant function \(1\) and
\(\chi_8\). Since \(R\) is principal, there are \(I(M)-1\) nonunit classes
of norm at most \(M\). Exactly \(I(\lfloor M/2\rfloor)\) are even,
by multiplication of ideals by \((\pi)\). We check both list sizes
with these formulas in each run.

\subsubsection{Counting the unit exponents}
We test \(a^f\pm u^k b^r\) without imposing a congruence on \(k\).
Both absolute values of \(a\) lie between \(\sqrt{n_a/u}\) and
\(\sqrt{u n_a}\), and similarly for \(b\). The larger product in
\eqref{eq:opposite-products} is therefore at least
\[
 (n_a^f n_b^r)^{1/2}u^{\max\{0,|k|-(f+r)/2\}},
\]
where we also used the geometric mean. Choose \(b_0\) with
\(e^{2H}<2^{b_0}\) by taking the bit length of the upper bound just
described. Write \(j_a=\lfloor\log_2 n_a\rfloor\) and define \(j_b\)
similarly. Since \(u^4>32\), a necessary condition is
\begin{equation}\label{eq:mixed-symmetric}
 f j_a+r j_b+
 \left\lfloor\tfrac54\max\{0,2|k|-f-r\}\right\rfloor\le2b_0.
\end{equation}
For each \(b\) we take every shift allowed by \(j_a\ge1\), once for
each sign and with \(k=0\) counted just once per sign. More explicitly,
put \(D=2b_0-rj_b-f\). If \(D<0\) there is no shift. Otherwise the range is
\[
 |k|\le
 \left\lfloor\frac{f+r+\lfloor(4D+3)/5\rfloor}{2}\right\rfloor .
\]
Thus differences of the ideal counts at the endpoints of the
dyadic intervals for \(n_b\) give a separate count of all signed
shifts. We order the first list by \(j_a\) and apply
\eqref{eq:mixed-symmetric} to its actual entries, including the
last partially filled word.

\subsubsection{Local conditions and the common divisor}
We take the first sixteen odd split primes \(p\equiv1\pmod h\)
for which \(-1\) and both images of \(u\) are \(h\)th powers. We find
them by trial division and enumeration of powers modulo \(p\).
Every unit is then an \(h\)th power in both components, so we test
the sum itself there, using the unreduced powers of \(a,b\) evaluated
in the residue fields. For \((4,5,r)\) we first group the lists by
the two residues at \(41\). In this family we use the next three
primes for intersections of sets of bits, followed by a table lookup
at the next prime and direct tests at the rest. For the other families
we start the intersections at the first prime. In every case we
test all \(32\) projections for each recorded pair.

For \(b=C+D\pi\) the index of the ideal generated by the bases is
\[
 [R:(a,b)]=\gcd\bigl(n_a,n_b,AD-BC,AC-2BD\bigr).
\]
Indeed the four elements \(a,\pi a,b,\pi b\) generate this ideal over
\(\Z\). The maximal minors of their coordinate matrix in the basis
\(1,\pi\) give precisely the displayed gcd, so the formula follows
from Smith normal form. An index of one would require a further
test of the target norm by exact arithmetic.

\begin{proposition}\label{prop:mixed-exclusion}
None of the signatures of Proposition~\ref{prop:remaining} admits
a primitive solution with three nonzero nonunit bases.
\end{proposition}

\begin{proof}
We generate the exponents by retaining those integers from \(4\) to
\(44\) with no proper divisor at least four. We sort triples with
repetitions and apply the exclusions of Proposition~\ref{prop:remaining}.
For \((4,5,r)\) we separate the three possible positions of the even
base. In the other families we impose no parity constraint. We obtain
the following counts.
\[
\begin{array}{@{}crrrrr@{}}\hline
 \text{Family}&\text{Signatures}&\text{Runs}&\text{Signed shifts}
 &\text{Records}&\text{Index one}\\ \hline
 (4,5,r)&12&36&23\,902\,542&26&0\\
 (4,7,r)&11&11&3\,615\,244&94&0\\
 (5,6,r)&11&11&10\,009\,286&72&0\\
 (5,7,r)&11&11&1\,752\,412&41&0\\ \hline
 \text{Total}&45&69&39\,279\,484&233&0\\ \hline
\end{array}
\]
Each signed shift of \(b\) can be paired with many first bases \(a\).
Three runs have an empty second list. Indeed, when \(x\) is even and
\(r=37,41,43\), the bound \(L_r<35.8\) forces \(|\N z|<7\), impossible for
an odd nonunit.

The file \file{audit/independent.csv} gives the counts for each run.
The \(233\) records distinguish signs and unit exponents. The two
enumerations use different local conditions and rounding conventions,
so their intermediate counts need not agree. In this enumeration
every record has index greater than one. As a further check,
\file{verification/prime\_witnesses.csv} gives a common prime ideal
for each pair. For the first pair \(51-10\pi,19+3\pi\) we have
\[
 51-10\cdot 3=21,\qquad 19+3\cdot 3=28,\qquad 3^2\equiv 2\pmod 7 .
\]
Hence \((7,\pi-3)\) divides both bases. We have thus excluded
every pair in the ranges required by Lemma~\ref{lem:mixed-bounds}
and \eqref{eq:mixed-symmetric}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose there were a nontrivial primitive solution in nonunits.
Replacing each exponent by a divisor at least four and absorbing the
quotient into its base preserves the three powered terms, the nonunit
condition and the prime ideals dividing each base. By Proposition~\ref{prop:remaining}
the reduced signature, up to permutation, must belong to one of
the four families just considered. This contradicts
Proposition~\ref{prop:mixed-exclusion}. Thus a prime ideal divides all
three bases. Since \(R\) is principal, they have a common prime
element.
\end{proof}

\subsection{Verification of the finite calculations}\label{sec:verification}
The Zenodo supplement~\cite{Data} contains the programs, bounds
and search results. To check the numerical
inequalities and the recorded congruence tests, one
runs the first command below from the directory containing
\file{bounds.py}. The second command also repeats the searches.
\begin{quote}\small
\begin{verbatim}
python3 -B verification/reproduce.py
python3 -B verification/reproduce.py --full
\end{verbatim}
\end{quote}
The latter requires a C++17 compiler supporting \(128\)-bit integers.
For the coverage check, there are \(\binom{136}{3}=410040\)
unordered triples with repetitions allowed and entries between
\(4\) and \(137\). For each triple the program records an exclusion,
allowing replacement of an exponent by a divisor as in
Section~\ref{sec:first}. The independent computation for the
\(45\) signatures of Proposition~\ref{prop:remaining} consists of
\(69\) runs, since the twelve signatures \((4,5,r)\) are each
treated in three cases.

The accompanying Lean files concern Proposition~\ref{prop:localtest}.
In \file{CheckX.lean} the statement \file{OrderTriple.boundX}
gives \(L\le\Phi_X\). Its hypothesis requires, for every prime
\(M\), a realization of the local conditions in a field of degree
at most \(DM\) with total local gain minus height at least \(L\).
In the proof of Proposition~\ref{prop:localtest} we take
\[
        L=\sum_\ell\sum_{v\mid\ell}n_vg_v\log\ell-h_G(P_U)
          \quad\text{and}\quad D=[E:\Q].
\]
The files include the deduction of the splitting condition from
the equations of the cover. The arithmetic verification of the
local bounds in Section~\ref{sec:local} and the finite computations
in Sections~\ref{sec:first} and~\ref{sec:mixed} are separate from
this formalization.


\enlargethispage{32pt}

\end{document}